\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{enumitem,microtype,booktabs,indentfirst}
\usepackage{xcolor}
\definecolor{referenceRed}{HTML}{B32028}
\definecolor{referenceBlue}{HTML}{337CAA}
\usepackage[colorlinks=true,hyperfootnotes=false,linkcolor=referenceRed,
  citecolor=referenceBlue,urlcolor=referenceBlue]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\setlist{itemsep=2pt,topsep=5pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\RHom}{RHom}
\DeclareMathOperator{\thick}{thick}
\DeclareMathOperator{\Loc}{Loc}
\DeclareMathOperator{\add}{add}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\gldim}{gldim}

\DeclareMathOperator{\fib}{fib}

\DeclareMathOperator{\Mod}{Mod}
\DeclareMathOperator{\modu}{mod}
\DeclareMathOperator{\rad}{rad}
\newcommand{\Db}{D^b}

\newcommand{\C}{\mathcal C}
\newcommand{\U}{\mathcal U}

\newcommand{\ot}{\otimes^{\mathbf L}}
\newcommand{\LL}{\Lambda}
\newcommand{\op}{\mathrm{op}}

\newcommand{\iso}{\simeq}

\title[Unbounded global dimension]{Unbounded global dimension in a fixed derived equivalence class}
\author{Qiyue Tang}
\begin{document}
\begin{abstract}
Over every field, we construct a finite-dimensional algebra of finite
global dimension whose derived equivalence class contains algebras of
every sufficiently large global dimension. This gives a negative answer
to a boundedness question of Kalck (2016).
\end{abstract}
\date{15 December 2026}
\subjclass[2020]{Primary 16E10; Secondary 16E35, 16G10, 18G80}
\keywords{Global dimension, derived equivalence, tilting, Serre functor}
\maketitle
\tableofcontents
\section{Introduction and the main statements}

Question 13.41 in Schr\"oer's \emph{Atlas of Finite-Dimensional Algebras}
asks whether, for a fixed finite-dimensional algebra $A$, the global
dimensions of the finite-dimensional algebras derived equivalent to $A$
have a uniform bound on their distance from $\gldim A$.
The question is attributed there to a communication from Martin Kalck in
January 2016 \cite[p.~247]{Atlas}. We work in the finite-global-dimension
case and obtain a negative answer.

\begin{theorem}\label{thm:main}
For every field $k$ there exist a finite-dimensional $k$-algebra $\Gamma$
of finite global dimension, finite-dimensional $k$-algebras $B_n$ for
$n\geq 0$, and integers $c,N$, such that
\[
B_0=\Gamma,\qquad
\Db(\modu B_n)\iso\Db(\modu\Gamma),\qquad
\gldim B_n<\infty
\]
for every $n$. With $d=\gldim\Gamma$, one may take $0\leq c\leq d$
and $N=d-c$; for this choice,
\[
\gldim B_n=n+c\qquad(n\geq N).
\]
In particular, every integer $g\geq\gldim\Gamma$ is attained as a
global dimension in this one derived equivalence class.
\end{theorem}

Happel and Ringel's theory of tilted algebras \cite{HappelRingel} and
Happel's study of bounded derived categories \cite{Happel} relate this
question to the way an equivalence is realized. A tilting module of
projective dimension at most one changes the global dimension by at
most one \cite[Theorem 13.42]{Atlas}. Rickard's derived Morita theorem
\cite{Rickard} permits arbitrary tilting complexes. Finiteness of global
dimension is still invariant \cite[Proposition 13.39]{Atlas}; the
one-step bound for tilting modules does not supply a uniform bound over
all tilting complexes based at a fixed algebra.

Kalck's two questions distinguish gaps from boundedness. The first,
Question 13.40, asks whether an integer between two attained global
dimensions must also be attained in their derived class. Chang and
Quanyu Tang \cite{ChangTang} construct gaps among gentle algebras.
The second, Question 13.41, asks for one bound for the entire class;
it is this second question that we answer. Our algebras arise from
an infinite sequence of tilting complexes based at a single ordinary
algebra.

The construction starts with a finite enhanced category and a marked thick
subcategory strictly preserved by the inverse Serre functor. Its finite
matrix construction follows the method introduced by Enomoto \cite{Eno}
and the matrix substitution of \cite{Tang}. We establish the construction
below with the complementary generator needed for this problem. The ordinary
algebra is obtained by the following completion procedure.

\begin{theorem}\label{thm:completion}
Let $\C$ be a smooth proper, idempotent-complete, dg-enhanced
$k$-linear triangulated category, with inverse Serre functor $\LL$.
Suppose $c=u\oplus q$ is a silting generator and
\begin{equation}\label{eq:relative}
\RHom_\C(c,q)\in D^{[0,0]}(k),
\qquad
\LL\thick(u)\subseteq\thick(u).
\end{equation}
Choose $d\geq0$ such that $\Hom(u,u[i])=0$ for $i<-d$.
After at most $d$ exceptional source attachments, there is a smooth
proper category $\C_d$ with a full tilting generator $P\oplus Q$ and
\[
\LL_d\thick(P)\subseteq\thick(P).
\]
If initially there exists
\[
Z\in{}^\perp\thick(u)\setminus\thick(u)^\perp,
\]
the same object under the successive fully faithful embeddings remains
a witness of this kind. In that case the final inverse-Serre inclusion
is strict. The algebra $\End_{\C_d}(P\oplus Q)$ is ordinary,
finite-dimensional and of finite global dimension.
\end{theorem}

The growth argument is useful independently of the existence construction.

\begin{theorem}\label{thm:growth}
Let $\Gamma$ be an ordinary finite-dimensional algebra of finite global
dimension, and identify $\per\Gamma$ with a smooth proper enhanced
category having a tilting generator $P\oplus Q$ corresponding to
$\Gamma$. Write $S$ for its Serre functor. If
\[
S^{-1}\thick(P)\subsetneq\thick(P),
\]
then the sequence of right $\add(P)$-approximation triangles
\begin{equation}\label{eq:recursion}
X_{n+1}\longrightarrow P_n\longrightarrow X_n
\longrightarrow X_{n+1}[1],\qquad X_0=Q,
\end{equation}
produces tilting generators $T_n=P\oplus X_n$ and ordinary
finite-dimensional algebras $B_n=\End(T_n)$ in this one fixed derived
class. Their global dimensions satisfy $\gldim B_n=n+c$ for all
sufficiently large $n$.
\end{theorem}

All changes of ambient category occur in the finite construction of
\cref{thm:completion}. The sequence in \cref{thm:growth} is subsequently
formed in one fixed category. Neither the field nor the ambient
derived equivalence class varies with $n$.


\section{A finite substitution with a prescribed image}\label{sec:substitution}
We use the finite matrix substitution of \cite[Sections 6--9]{Tang},
based on the construction of \cite{Eno}. We prove the substitution
and its image criterion in this section.

Use left dg modules, and multiply paths as functions. Let $n=40$ and
order the vertices $I$ in five levels
\[
 \{p\},\quad\{o\},\quad\{0,\ldots,n\},\quad\{\rho\},\quad\{t\}.
\]
For a sufficiently large integer $m$ put
$z_o=z_\rho=z_t=1$ and $z_a=m^{3(n+1)}$ for $0\le a\le n$.
Write $S=\prod_{i\in I}ke_i$ and let $V_v$ be the right $S$-space
with multiplicity matrix $T=(t_{vi})$ given by
$t_{pi}=1$ and $t_{vi}=z_v+\delta_{vi}$ for $v\ne p$.
We call $i$ a label, and a basis index within $V_ve_i$ a position.
The algebra $K$ has the vertex identities and, from each $v$ to each
$w$ in a strictly later level, the entire space $\Hom_S(V_v,V_w)$,
with the indicated composition. For a left $S$-module $X$, the diagram
$(V_v\otimes_S X)_v$ with these actions is called standard.

\begin{proposition}\label[proposition]{prop:substitution}
There is a dg algebra $L$ freely generated as a graded path algebra
on these vertices by finitely many arrows in degrees $0,-1,-2$.
Its ordinary quiver of degree-zero generators is acyclic,
$A=H^0L$ is split basic on all the vertices, and there is a
vertex-preserving homomorphism $K\to A$. A dg $L$-bimodule $P_L$
with $e_vP_L=V_v\otimes_S L$ as right dg modules has the following
properties:
\begin{enumerate}
\item $f=P_L\otimes_L-$ is fully faithful on $\mathcal D(L)$;
\item on ordinary $A$-modules of any dimension, its essential image
is exactly the modules restricting to standard $K$-diagrams.
\end{enumerate}
\end{proposition}

The first property requires a chain-level check. We begin with this
check in abstract form. We then give the path and matrix constructions
which supply every hypothesis.

\subsection{Comparing the two diagonals}
For a free nonpositive dg path algebra $R$ as above, a substitution
means matrices $\varphi(x)$ for the left action of each arrow $x$
on $P_R$ with the stated right basis. The entries lie in the appropriate
corners of $R$ and satisfy $d\varphi(x)=\varphi(dx)$. In particular,
\[
 e_vH^i(P_R\otimes_R M)=\bigoplus_a(e_aH^iM)^{t_{va}} .
\]
In this subsection write $A=H^0R$, $P=P_R\otimes_R A$,
$P_R^\vee=\Hom_{R^{\op}}(P_R,R)$, $P^\vee=A\otimes_RP_R^\vee$,
and set, using ordinary tensors,
\[
 \Phi(M)=P^\vee\otimes_A M\otimes_A P,\qquad
 [a,b]=Ae_b\otimes_k e_a A.
\]
Here $P,P^\vee$ are ordinary bimodules. If $C_W$ counts the
indecomposable summands $[a,b]$ of a finite projective bimodule
$W$ in entry $(a,b)$, then $C_{\Phi W}=T^\top C_W T$
by expanding both endpoints. We need no left exactness of $\Phi$.

A projective model $\mathcal Q$ for $A\ot_R A$ in homological
degrees has $\bigoplus_v[v,v]$ in degree zero, and a copy of $[a,b]$
generated by $\delta x$ in degree $r+1$ for each arrow
$x:a\to b$ of degree $-r$. The differential is
\[
 \delta x\longmapsto
 \begin{cases}\bar x\otimes e_a-e_b\otimes\bar x&r=0,\\
 \delta(dx)&r>0 .
 \end{cases}
\]
Apply the ordinary product rule for $\delta$ before reducing coefficients
to $A$. The map
\begin{equation}\label{fd:counit}
 \Phi\mathcal Q\longrightarrow\mathcal Q
\end{equation}
pairs identical coordinates at vertices and sends the symbol at a pair
of coordinates $(\beta,\alpha)$ to
$\delta(\varphi(x)_{\beta\alpha})$.
If this map is a quasi-isomorphism then $P_R\otimes_R-$ is fully
faithful.

Indeed, in $R\otimes_S R$ the kernel $\Omega$ of multiplication
is graded free as a bimodule on $x\otimes e_a-e_b\otimes x$:
for each word the successive differences of its cuts form a basis of
its kernel. The cone of the inclusion is a finite cell resolution
$\widetilde R$ of $R$ by filtering first by vertices and then by
increasing $r$, since $dx$ has smaller weight. Reducing on both
sides gives the displayed model: identify $\delta x$ with $(-1)^r$
times the suspended symbol, using
$\sigma(u\,\delta x\,v)=(-1)^{|u|}u\,\sigma(\delta x)v$.
Surviving outer coefficients have degree zero.

The left adjoint to substitution is $P_R^\vee\ot_R-$ by finite
right duality. Represent its counit at $R$ by
\[
 P_R^\vee\otimes_R\widetilde R\otimes_RP_R\longrightarrow\widetilde R .
\]
Before suspension use coordinate evaluation on the vertex terms
and the universal derivative of each matrix entry on $\Omega$.
The difference of endpoint cuts gives the square for the inclusion,
the product rule gives compatibility with $d$ by the dg identities,
and augmentation gives evaluation. Both models are finite cell up
to summands by the unshifted coordinate bases on the outer sides;
their derived reductions are precisely \eqref{fd:counit}.
For a bounded-above dg module with top cohomology in degree $b$,
tensoring on the appropriate side with $H^0R$ preserves this top:
truncate below the top and use the connective tensor bound
$\sup(M\ot_R N)\le\sup M+\sup N$ and the ordinary tensor of the top
cohomologies in that degree. These assertions follow from the
two-sided bar filtration over $S$: length $l$ shifts the upper
bound down by $l$, and length one imposes the $H^0R$-balancing
relations on length zero. Thus reducing twice detects the counit
cone, which is bounded above. The counit is invertible and remains
so upon derived tensor with any module.

\subsection{Splitting the discrepancy}
Let $C$ be a finite acyclic path algebra, with relations $f_r$ having
no constant terms. Separate them into structural laws defining $A'$
and tests, with full quotient $A$. Freely add an arrow $r$ of
degree $-1$ parallel to each $f_r$, with $dr=f_r$, giving $R_1$.
We seek a substitution on $R_1$ sending structural symbols to zero
and test symbols to matrices of scalar combinations of symbols.
It induces exact functors $F':C\text{-}\Mod\to A'\text{-}\Mod$
and $F:A\text{-}\Mod\to A\text{-}\Mod$.

For $A$-modules $X,Y$ an assignment is a family of maps
$\psi_r:X_a\to Y_b$ on the symbols $r:a\to b$, evaluated on $urv$
as $Y(u)\psi_rX(v)$. An identity is an element $z\in R_1^{-1}$
with $dz=0$; to respect it means $\psi(z)=0$.
A variation assigns arbitrary maps to the degree-zero arrows
and differentiates every relation by the product rule with left
action on $Y$ and right on $X$. It respects all identities by
differentiating $dz=0$, since varying an outer path leaves a
relation acting on a module. Substitution of assignments uses the
symbol matrices.

Let $V,V'$ be the kernels in degree two of $\mathcal Q,\Phi\mathcal Q$
for $R_1$, and $\mu:V'\to V$ the comparison. Then
$V\simeq H^{-1}R_1$, with $[z]\mapsto\delta z$. Indeed the triangle
of the fibre of $R_1\to A$ after left reduction identifies
$H^{-2}(A\ot_{R_1} A)$ with $H^{-1}$ of the fibre by the top
calculation. The connecting morphism takes the cut of a cycle to
its class up to the fixed suspension sign, since before right
reduction its boundary is $\pm 1\otimes z$. For $J\subset V$
a subbimodule let $I(J)=\operatorname{im}(\Phi J\to V')$.

\begin{lemma}\label{fd:split}
Assume the following.
\begin{enumerate}
\item[(a)] $F'$ is fully faithful and preserves and reflects
$\Ext^1$ isomorphically on finite-dimensional modules.
\item[(b)] $F'M$ passes the tests exactly when the $C$-module $M$
factors through $A$.
\item[(c)] For $X={}_AA$, $Y=D_k(A_A)$, substitution of assignments
is injective.
\item[(d)] For this pair there is a finite list of identities such that
each assignment on $(FX,FY)$ respecting the list comes, up to a
variation, from one on $(X,Y)$ respecting that same list.
\end{enumerate}
Then \eqref{fd:counit} is an isomorphism on homology in degrees
zero and one, and for a projective $U$ and some $J\subset V$ we have
\[
 V'=U\oplus V,\qquad \mu=\operatorname{pr}_V,\qquad
 I(J)=U\oplus J,\qquad
 C_U=T^\top E T-E,\quad
 E=C_{\mathcal Q_0}-C_{\mathcal Q_1}+C_{\mathcal Q_2}.
\]
\end{lemma}
\begin{proof}
The assertion of (a) descends to $F$ by (b) applied to the lifted
middle term of each extension. Identify $\Hom_k(X,Y)$ with
$D_k(A^e)$ by sending $h$ to $[a\otimes b^{\op}\mapsto h(b)(a)]$.
Thus maps from a bimodule into this space compute its vector-space
dual, and dualizing after $\Phi$ amounts by adjunction to using
$FX,FY$. The dual complexes have vertex maps, arrow maps and
assignments in successive degrees. Their differentials are changes
of splitting and variations. Block upper triangular presentations
of extensions therefore compute $\Hom,\Ext^1$ in the first two
degrees, while the last cohomology is assignments modulo variations.
The dual comparison is substitution throughout.

If a substituted assignment is a variation, its structural components
are zero, so its arrow maps describe an $A'$-extension. By (a) they
come from old arrow maps up to changing the splitting; such changes
vanish on relations. Differentiation of the substitution identities
and (c) now identify the original assignment with the old variation.
Thus $\mu$ is onto. With $U=\ker\mu$ the comparison cone gives
\[
 0\to U\to\Phi\mathcal Q_2\to\Phi\mathcal Q_1\oplus\mathcal Q_2
 \to\Phi\mathcal Q_0\oplus\mathcal Q_1\to\mathcal Q_0\to0 .
\]
Splitting from the right gives the stated count, projectivity and
a retraction to $U$ which restricts to $V'$.
Let $J_0$ be generated by the reduced cuts of the specified identities.
Their assignments give the annihilators of $J_0$ and $I(J_0)$
respectively. By (d),
$I(J_0)^\perp\subset\mu^*(J_0^\perp)$, i.e.\
$\mu^{-1}(J_0)\subset I(J_0)$. Iterating $J_{i+1}=\mu I(J_i)$
gives an increasing chain which stabilizes in $V$; its limit $J$
satisfies the claim because $U\subset I(J_0)$.
\end{proof}

\paragraph{A lifting criterion.}
Suppose $W,H$ are finite projective bimodules and
$D:W\to H\oplus V$ takes values in $H\oplus J$. Apply $\Phi$
to this factorization and map $\Phi J$ onto $I(J)$ to obtain
$\bar D$. It suffices to construct a quasi-isomorphism
\begin{equation}\label{fd:two}
 (\Phi W\xrightarrow{\bar D}\Phi H\oplus U\oplus V)
 \longrightarrow(W\xrightarrow D H\oplus V)
\end{equation}
which on $U\oplus V$ is precisely $(0,\mu)$.

To see this, first add one closed generator $h$ of degree $-1$
per summand of $H$. The new summands $ChC$ have boundaries
$\mathfrak a hC+Ch\mathfrak a$, $\mathfrak a=\ker(C\to A)$:
differentiate words containing $h$ and one old relation symbol;
two closed symbols give zero. Thus degree $-1$ cohomology becomes
$H\oplus V$. Choose cycles entrywise for the prescribed images
of $\Phi H$. Next add degree $-2$ symbols $w$ for $W$, with
$dw$ representing $D(w)$. Lift the source map of \eqref{fd:two}
using coefficients in $C$ and expressions linear in $w$ to obtain
matrices $\varphi_0(w)$. On the earlier symbols substitution on
cohomology is $\mu$ by the cut calculation. Hence commutativity
of \eqref{fd:two} says entrywise, already before adjoining $W$,
\[
 \varphi(dw)-d\varphi_0(w)=db_w .
\]
Set $\varphi(w)=\varphi_0(w)+b_w$. Each term of $b_w$ contains
two degree $-1$ symbols and its derivative reduces to zero. We have
an actual dg action without changing the prescribed comparison.
The reduced diagonals now have top two homologies given by the
kernel and cokernel in \eqref{fd:two}, since the old kernels are
$V$ and $V'$ and the new closed symbols add $H$ and $\Phi H$.
The lower two are unchanged. This proves the criterion by
\eqref{fd:counit}.

\subsection{Realizing the comparison by path matrices}
We explain what paths suffice, still assuming Lemma~\ref{fd:split}.
Here $F(\gamma)$ denotes the substituted matrix of a path in $A$
and the units of $K$ have their standard matrices. In $\bigoplus_{v\ne p}V_v$
each label has $s=\sum_{v\ne p}z_v$ common positions indexed by a set
$\mathcal Y$, and each label other than $p$ has one additional
position. Swap each additional position with the same designated
common position at $c=1$, separately for each such label. Thus all
extra positions now occur at $c$, while a common position's vertex
can depend on its label. Write $g_{y,a}$ for the unit path from $p$
to common position $y$ on label $a$, $g_y$ for their sum, and $E_+$
for the sum of the units to the extra positions. Sums with different
targets are understood as tuples out of $p$. Fix five other common
positions at $c$, denoted $b,1,2,3,4$.

For each degree-zero arrow $\alpha:i\to j$ require a path $q_\alpha:p\to c$
whose matrix has just one entry, $\alpha$ from $i$ to position $b$
on $j$. For tuples $f=(f_j:p\to j)_j$ write $f[y]$ for the matrix
placing $f_j$ from label $p$ to position $y$ on label $j$ at $c$
and zero elsewhere. Our other requirement is a path $\ell:p\to c$
satisfying
\begin{equation}\label{fd:feedback}
 F(\ell)=\ell[b]+\lambda 1_p[4]+\sum_{y=1}^4 f_y[y]
\end{equation}
for arbitrary $\lambda\in k$ and $f_y$ in the span of
$g_{z,a},q_\alpha,E_+$, each extended by zero. Here and below paths
may be linear combinations.

For this calculation only, use source rows, multiplying maps in
traversal order. The entry $\gamma z\delta:[a,e]\to[i,j]$ uses
$\gamma:j\to e$ and $\delta:a\to i$. After applying $\Phi$ its
coefficients from coordinates $(\xi,\eta)$ to $(\xi',\eta')$ are
$F(\gamma)_{\eta,\eta'}$ on the left and
$F(\delta)_{\xi',\xi}$ on the right. Successive maps concatenate
the left coefficients in product order and the right ones in reverse.

Write the integer matrix $E$ of Lemma~\ref{fd:split} as
$C_{W_0}-C_{H_0}$. Using one diagonal position at each vertex,
write $\Phi W_0=W_0\oplus W_1$ and
$\Phi H_0=H_0\oplus H_1$; then $W_1\simeq H_1\oplus U$ by the count.
Add $M$ copies $W_+,H_+$ of $\bigoplus_{i\ne p}[p,i]$ and
$\bigoplus_{j\ne p}[j,p]$, respectively. In entry $(u,v)$ write
$\gamma\otimes\delta$ for the rule
$w_{i,u}\mapsto\sum_j\gamma_i h_{j,v}\delta_j$ on their generators.
Use $W=W_0\oplus W_+$, $H=H_0\oplus H_+$ and
\begin{align*}
 D&=\begin{pmatrix}0&A_0\\ B_0&D_+\end{pmatrix}
   :W\to(H_0\oplus J)\oplus H_+,\\
 (D_+)_{uv}&=C_{uv}+\delta_{uv} E_+\otimes E_+
            +E_+\otimes\ell_{uv}+r_{uv}\otimes E_+ .
\end{align*}
The array $C$ uses only $g_{y,a},q_\alpha$ in its path pairs;
both $\ell$ and $r$ will satisfy \eqref{fd:feedback} entrywise.

\paragraph{Fixed entries and cancellation.}
For every generator of $W_0$ at $[a,e]$ and each pair of substituted
coordinates put in $A_0$ a term $\gamma h_{t,v}\delta$ on a fresh copy.
Use the units $\gamma:p\to e$, $\delta:a\to t$ selecting that pair.
For coincident endpoints take the identity, projecting to the
specified copy of that coordinate at the other end of the identity.
The resulting coordinate projections retract $A_1=\Phi A_0$:
each selected output reads just the chosen input by the unit rule.
For a finite homogeneous generating set of $H_0\oplus J$, take each
generator $z$ at $[a,e]$ and each substituted pair. In $B_0$ use
$w_{t,u}\mapsto\gamma z\delta$ on another fresh copy, with
$\gamma:e\to t$, $\delta:p\to a$ the selecting units (again using
identities if necessary), zero on the other generators of this copy.
Right exactness gives a surjection $B_1$ onto
$\Phi H_0\oplus U\oplus J$ after substitution and projection to the
image of $\Phi J$. All fixed copies are distinct and their positions
at $t$ are common, including the position renamed in the swap.

At $[a,e]$ the substituted auxiliary part has all common rows and
columns and an extra row for $e\ne p$, an extra column for $a\ne p$.
When both exist the term $E_+\otimes E_+$ identifies them as an
isolated isomorphism: the $\ell,r$ matrices start on label $p$ and end
only on common positions. The uncancelled extra rows and columns
are exactly $W_+,H_+$. Writing $P=\Phi C$ on common positions, the
remaining matrix has form
\[
 \begin{pmatrix}0&0&A_1\\0&0&L_+\\B_1&R_+&P\end{pmatrix},
 \qquad X=\binom{A_1}{L_+},\quad Y=(B_1,R_+).
\]
Here $L_+$ reads $F(\ell_{uj})$ at output $(j,y)$ as right
coefficient; $R_+$ reads $F(r_{iv})$ at $(i,z)$ as left coefficient.
For invertible $P$ project sources $(s',c')\mapsto s'$ and targets
$(t',z')\mapsto t'-z'P^{-1}Y$. This leaves $-XP^{-1}Y$, with
contractible kernel $c'\mapsto(c'Y,c'P)$. Require the four blocks to be
\[
 d_1:W_1\xrightarrow{\sim}H_1\oplus U,\qquad
 d_2=A_0,\qquad d_3=B_0,\qquad D_+
\]
extended by zero on the complementary summands. Removing $d_1$
then gives \eqref{fd:two}: on $U\oplus V$ the first projection has
$z'=0$ and the last removes exactly $U$.

\paragraph{A permutation and its correction.}
Use $m_0$ initial copies for the fixed entries and private intermediate
positions specified below. Take $N$ more copies, $M=m_0+N$.
Write $\mathcal Y_0=\mathcal Y\setminus\{b,1,2,3,4\}$, $h=|\mathcal Y_0|\ge2$.
Take $N$ divisible by $2,3,h$. Begin $C_0$ with diagonal initial
entries $\sum_y g_y\otimes g_y$. On the other copies use the lists
\[
 (b,1)\mapsto(1,2),\qquad (2,3,4)\mapsto(b,3,4),\qquad
 \mathcal Y_0\mapsto\mathcal Y_0
\]
in any fixed order of $\mathcal Y_0$. Independently for each list
$(c_u)_{u=1}^d\mapsto(a_v)_{v=1}^d$, partition the $N$ copies
into groups of $d$, adding $g_{a_v}\otimes g_{c_u}$ in local entry
$(u,v)$. Thus $P_0^{-1}=(\Phi C_0)^{-1}$ sends column $(v,c_u)$
to row $(u,a_v)$ at each label pair and is identity initially.

Set $\ell_{uj}=0$ for initial $j$ and $r_{iv}=0$ for initial $i$.
A match $(j,y)\mapsto(i,z)$ with $L_+$ coefficients $\delta_u$
and $R_+$ coefficients $-\gamma_v$ contributes the array
$(\gamma_v\otimes\delta_u)_{uv}$ to $-L_+P_0^{-1}R_+$.
For $y=b$ prescribe $F(r_{iv})$ at $z$ to be $-\delta_{jv}E_+$;
for $z=b$ prescribe $F(\ell_{uj})$ at $y$ to be $-\delta_{ui}E_+$.
No match does both. Thus these matches give exactly the terms
$E_+\otimes\ell+r\otimes E_+$ for the paths eventually chosen.
There are $3N$ further matches within $1,2,3,4$.
Of the $N/3$ matches $4\mapsto4$ reserve one per fixed copy:
for a $B_0$ copy prescribe $1_p$ in the matched $L_+$ column
on that copy alone and zero in the $R_+$ row, and conversely
for an $A_0$ copy. This identifies the needed $[p,e]$ columns
with the selected copies of $W_+$ and $[a,p]$ rows with those of $H_+$.

Choose a retraction $a$ of $A_1$ and lifts
$\widetilde d_1,\widetilde d_3$ through $B_1$ by projectivity,
the latter supported on the fixed $B_0$ copies only. On the columns
used by $A_1$ and the reserved $L_+$ columns, towards rows used by
$B_1$ and reserved $R_+$ rows, require the following submatrix of $P^{-1}$:
\[
 \begin{pmatrix}-a\widetilde d_1&-a d_2\\
                 -\widetilde d_3&0\end{pmatrix}.
\]
The old submatrix is zero by disjointness. Identify each end row
with its matched column. For each path pair in an expansion of these
entries draw a separate chain in a column matrix $D'$, with first
and last edges scalar and all interiors on private initial copies
at position $b$. A scalar edge on $[a,e]$ in $P_0D'$ from matched
row position $y$ to new column position $z$ uses
$g_{y,e}\otimes g_{z,a}$. Interior edges for an arrow
$\alpha:d\to e$ use
\[
 q_\alpha\otimes g_{b,i}:[i,e]\to[i,d],
 \qquad g_{b,j}\otimes q_\alpha:[d,j]\to[e,j].
\]
These build the left path in product order and the right path
in reverse, so $P_0D'=\Phi\Delta$ for an allowed array $\Delta$.
Starts, ends and interiors are mutually disjoint; thus $D'$ is
nilpotent. For $C=C_0+\Delta$ we have
$P^{-1}=\sum_l(-D')^l P_0^{-1}$. Multiply the first edge of each
length-$l$ chain by $(-1)^l$ times its desired scalar.
No chain changes $L_+P_0^{-1}R_+$: every nonempty subchain has
an initial-copy endpoint unless it joins two reserved matches,
and no such chain was added. The same support argument leaves
the other three projected blocks exactly as prescribed.

The fixed copies (say $r_0$ in number), lifts and expansions can be
chosen first, using the first $r_0$ matches $4\mapsto4$. Thus $m_0$
and the number of terms of $\Delta$ are independent of $N$.
For $\kappa_0=(s+1)m_0+\#\Delta$, take
$N\ge\max(3r_0,3(\kappa_0+r_0)/2)$ with the required divisibilities.
The array $C+\operatorname{diag}(E_+\otimes E_+)$ needs at most
\[
 \kappa_0+N(1+1/2+1/3+1/h)\le\kappa_0+7N/3\le 3N-r_0
\]
matches: each group in a list uses one array of the indicated
separated form. Realize these in the remaining matches and set
unused entries to zero. Equation~\eqref{fd:feedback} supplies the
paths with all these simultaneous coefficients, proving
$-L_+P^{-1}R_+=D_+$ and hence the lifting criterion.

\subsection{A finite quiver and its relations}
We now construct the ordinary presentation and substitution on $R_1$.
In the rest of this section products again denote ordinary composition.
Reuse $W,H$ for the coordinate spaces
\[
 W=(k^m)^{\otimes3},\qquad H=W_1\otimes\cdots\otimes W_n\otimes W',
 \qquad W_a=W'=W .
\]
Call a basis index of $W$ a tag, with $0=(1,1,1)$ first. There
are three positions $k^m$ in each active slot $W_a$ and three in the
auxiliary slot $W'$. At a line vertex $a=0,\ldots,n$ the standard
diagram has space $(H\otimes_k X)\oplus X_a$ (common and extra),
where $X=\bigoplus_iX_i$. Use as arrows every interlevel matrix
unit of $K$ and, for each step $a=1,\ldots,n$, arrows
$y_a:a-1\to a$ indexed by the tags. This defines $C$.
Include all products of two composable units, zero products as well,
as structural equations.

\paragraph{Exactness on the five levels.}
Write $F_K$ for the standard diagram functor. For each level $l$
form the complex of $S$-bimodules
\[
 \bigoplus_{v\in l}V_v^*\otimes_k V_v\longrightarrow S
 \qquad\text{in degrees }1,0,
\]
contracting equal labels and killing unequal ones, $V_v^*=D_kV_v$.
Each map is onto. Their tensor product over $S$ in descending level
order has homology only in degree five, since each complex splits
over $S^e$. Applying $\Hom_{S^e}(-,\Hom_k(X,Y))$ gives the
augmented normalized bar cochains of $K$ between $F_KX,F_KY$,
with cochain degree $j$ at position $j+1$. Indeed adjacent factors
$V_w\otimes_S V_v^*$ give the full arrow space from $v$ to $w$;
contractions are precisely the compositions and the end actions.
Thus $F_K$ is fully faithful with $\Ext^j_K(F_KX,F_KY)=0$ for
$1\le j\le3$. In particular errors on binary products satisfying
triple associativity can be removed by a variation: these are the
bar cocycles and coboundaries in degree two.

\paragraph{Coordinates on the line.}
Denote units between outside vertices $p,o,\rho,t$ by $d$.
Into and out of a line vertex use $a^\circ,b_a$ for extra units
and $A_{a,h},C_{a,h}$ for common units at a basis vector $h$ of $H$.
For each such family fix the outside coordinate and label and allow
$h$ to vary; write $A_{a,h}$ linearly in $h$.

The substitution on $K$ is standard. Each tag specifies a letter:
the action on the common space is the same operator at every step,
zero on the extra blocks. An operator can read old arrows of $C$;
an old arrow is not its substituted operator. A constant $\kappa$
has matrix $\rho_i(\kappa)$ on $H$ at label $i$, uniform except for
$Z_v$, acting as $\delta_{iv}$. The first tag $u$ is the common
identity and every unnamed tag a zero constant. Impose the structural
incidences
\begin{equation}\label{fd:inc}
 y_a(a-1)^\circ=0,\qquad b_ay_a=0,\qquad
 \kappa_a A_{a-1,h}=A_{a,\rho_i(\kappa)h}
\end{equation}
for all indicated units and applicable letters. The other relations
are imposed on every interval of the declared length on the line.
Impose $yu=uy$ for named letters. Suppress $u$ by padding words
on the right with copies of it. Slides and binary constant laws
are short (length two); variable laws other than slides and all
tests are long (length nine). There is also one long constant law
per mask of a short table below.

\begin{enumerate}
\item On each position name $x_i=E_{i1}$, $f_i=E_{1i}$,
$d_i=E_{ii}$, using one name at $i=1$. Whenever a binary product of named units is zero or another named unit,
impose that equality. Also impose $\sum_i d_i=1$ and commutation
between positions. These give the whole matrix algebra
since $x_if_j$ multiply as matrix units. Define by binary products
the first projections $P_a$ on $W_a$, $\Pi$ on $W'$ and $P^\star$
on $H$. For these and their intermediate products impose
idempotence, pairwise commutation, absorption for nested supports
and commutation with units on disjoint positions. Require
$\sum Z_v=1$, $Z_v Z_w=\delta_{vw}Z_v$ and commutation with all
uniform constants.
\item A scalar letter $Y$ for $d,a^\circ$ or $b_a$ from $v$ to $w$
is the old arrow acting with identity on $H$; use the same notation
as for the arrow. Require $Y=Z_w YZ_v$ and commutation with all
uniform constants. Store incoming units from $v$ as the first row
$B_a=(A_{a,h})_h$ and outgoing units towards $w$ as the first column
$C_a=(C_{a,h})_h$, with other entries zero. Prescribe
\[
 B_a=P^\star Z_a B_a Z_v,\qquad C_a=Z_w C_a Z_a P^\star .
\]
\item Store the entire list of old $y_a$ in column zero of $G_a$ on
$W_a$, with other columns zero, tensored by identities elsewhere.
Require $G_a=Z_aG_a Z_{a-1}P_a$. For every nonempty step interval
$J:v\to w$ name its product $G_J$, with singleton letters $G_a$.
For all nonempty ordered splits $J=J_1\sqcup J_2$ and $a\in J$ impose
\[
 G_J=G_{J_2}G_{J_1},\quad G_J=Z_w G_J Z_v,\quad G_J P_a=G_J.
\]
Commute $G_J$ past position units and projection products outside
its slots. The index $J$ always refers to the old steps being read,
not the location of this letter in a line equation.
\end{enumerate}

\paragraph{Tests.}
Use $T_{a,y}=f_if_jf_l$, $P_{a,y}=d_id_jd_l$ on the three positions
of $W_a$ for $y=(i,j,l)$. Then $g_a(y)=T_{a,y}G_a$ acts as the old
$y_a$ times $P_a$. Set $D_a=1-\sum_{y\ \mathrm{named}}P_{a,y}$.
There are three types of tests.
\begin{enumerate}
\item Encode the unit products using scalar letters, rows and columns.
At outside intermediate vertices use the usual matrix-unit rule.
At a line vertex impose $C_a B_a=d$ for matching labels and zero
otherwise (the common indices have their Kronecker delta in $d$),
$C_a a^\circ=b_a B_a=0$, and the unit rule for $b_a a^\circ$.
\item Encode \eqref{fd:inc} by
\begin{equation}\label{fd:encoded}
 \begin{gathered}
 G_a(a-1)^\circ=0,\qquad b_aG_a=0,\\
 g_a(\kappa)B_{a-1}=B_a\bar\kappa
       \quad(\kappa\text{ a named constant}),\qquad
 D_a G_a B_{a-1}=0 .
 \end{gathered}
\end{equation}
Here $\bar\kappa$ is the same uniform constant or, for $Z_v$,
the scalar $\delta_{iv}$ at the incoming label $i$.
\item For every interval $I'$ of length two or nine use a constant
$Q_{I'}$ and the test $Q_{I'}G_{I'}=0$. For each line relation on
$I'$, tests included, assign a separate tag in the first slot of
$I'$ with first tags elsewhere on $I'$. This output row of $Q_{I'}$
is the relation's coefficient row on old words ordered chronologically.
Other rows vanish. On $W'$ use $\Pi$, and outside $I'$ use identity.
The list records letter names, not the entries of the matrices they
will denote.
\end{enumerate}

\paragraph{Presenting the tables.}
For one table write its array on the active slots as $N^+-N^-$ with
zero-one arrays. For $N=N^\pm$ name a mask $Z^\pm$ whose diagonal on
$I',W'$ at word $x$ and auxiliary tag $y$ is $N_{yx}$.
All masks in the construction are identity on the remaining tensor
factors; impose idempotence, commutation with diagonal units on
the indicated positions and with all units elsewhere. Realize $Q_{I'}$
by binary definitions as
\[
 Q_{I'}=U_0L_0(Z^+-Z^-)R_0,\qquad
 L_j=\sum_i f_i,\quad R_j=\sum_i x'_i,\quad U_j=\sum_i x_i f'_i .
\]
Here $L_0$ denotes the product of the $L_j$ over all active positions
of $I'$; $R_0,U_0$ are the products over the three auxiliary
positions (primed), paired for $U_j$ with the first slot of $I'$.
Indeed $R_0$ creates the possible tags from the first auxiliary
coordinate, the masks select them, $L_0$ collapses the input, and
$U_0$ transfers the auxiliary tag to the first slot and resets it.
Name the intermediate products, commuting all factors and products
with units outside their supports. Impose $\Pi Q_{I'}=Q_{I'}=Q_{I'}\Pi$.
Commute disjoint $G_J$ with all these factors, masks and products
by long laws. Only for $|I'|=2$ impose also
\begin{equation}\label{fd:mask}
 Z^\pm=\sum_{x,y}N^\pm_{yx}
 \Big(\prod_{a\in I'}P_{a,x_a}\Big)D'_y ,
\end{equation}
where $D'_y$ is the product of the three diagonal units for tag $y$
on $W'$. Each term has length nine.

For every interval $J$ stack the $Q_{I'}$, $I'\subseteq J$, of both
lengths into a column $Q$ if nonempty. On the slots of $J$ and $W'$
choose a nonsingular minor of full rank (possibly zero). Let
$P=\operatorname{diag}(P_{I'})$ and $R$ mask its rows and columns,
respectively. Use the same mask laws and take $M=(M_{I'})$ to be the
inverse on this minor, extended by zero and tensored with identities
off these slots. All names are private to this stack. Encode
$M=RMP,\ QMQ=Q$ by short laws with fresh names:
\begin{equation}\label{fd:stack}
 N_{I'}=R M_{I'},\quad M_{I'}=N_{I'}P_{I'},\quad
 S_J=\sum_{I'\subseteq J} M_{I'}Q_{I'},\quad Q_{I'} S_J=Q_{I'} .
\end{equation}
In particular $Q$ maps the selected column subspace isomorphically
onto its image, and $PQ$ maps it onto the selected row subspace.

\paragraph{Additional path letters.}
Include long variable definitions in succession for the following
operators, using intermediate names as needed. The expression
$\sum_{i,j} x_i f_j Y x_i f_j$ transposes one position of a matrix
without reversing the paths in its entries. Applying it successively
transposes the $H$-indices. Thus all old arrow families can be stored
in first rows: take $YP^\star$ for scalars, $B_a$, the transpose of
$C_a$, and the transpose of $G_aP^\star$. Position units move
a row to any desired index. Move a family from $v$ to $w$ to row
$b$ and call the resulting letter $Y$. With $A^v_{0,h}:p\to0$ the
incoming units of label $v$, the paths $Y_1 A^v_{0,h}$, for columns
storing arrows $\alpha$, give $q_\alpha$. The first row of
$g_1(Y)B_0^v$ is precisely $(Y_1 A^v_{0,h})_h$.

The indicated spanning families suffice: their linear combinations
need no new names. Take a family $(f_h)_h$ of the tuples $g_{z,a},q_\alpha,E_+$
from \eqref{fd:feedback}. Their rows are available by the preceding
construction: use incoming and scalar units for the $g$'s and
sum the exchanged incoming entries at $c$ in a single first column
for $E_+$. For each reserved $y=1,2,3,4$ define a new letter $Y$
on input label $p$ by adding the family's row moved to $y$ to the
row $g_1(Y)B_0^p$ moved to $b$. This is not recursive: the right
side selects the old arrow by its tag from $G_1$. Then
$\ell_h=Y_1 A^p_{0,h}$ satisfies
$F(\ell_h)=\ell_h[b]+f_h[y]$. For the term $1_p[4]$ use instead
$P^\star Z_p$ moved to $4$ plus $g_1(Y)B_0^pP^\star$ moved to
$b$, and take the first column. Linearity gives \eqref{fd:feedback}.

\paragraph{Finiteness and order.}
There are $3(n+1)$ positions with $3m-2$ unit names each.
No interlevel unit has two line endpoints. Its varying $H$-index
is in a row or column; all other indices in a family are bounded
in terms of $n$ alone, including the outside multiplicities (at
most two). The step arrows fit in one column per step, and moving
or transposing a family takes boundedly many definitions. Tables
and stack blocks also require boundedly many names. Thus there are
$O_n(m)$ names, versus $m^3$ tags. Per interval there are $O_n(m^2)$
binary unit products and commutations and $O_n(m)$ other laws:
a sum is one relation and a test uses a whole array, not one law
per entry. Hence a sufficiently large $m$ also supplies all output
tags. Fix distinct names first. Form the short lists, then their
tables, then \eqref{fd:mask} and the long lists, then the long tables.
Finally choose the stack minors over $k$ and insert the resulting
constants in \eqref{fd:inc}. The lists use only the names of the
minor matrices, never their entries. Using distinct words in sums,
fresh intermediates and omitting tautologies, the line coefficients
are $0,\pm1$; the signs may agree in characteristic two.

\paragraph{Reading modules and symbols.}
On a standard diagram the structural incidences fix the constants
and remove the extra blocks. Slides identify the common operators
at successive steps. Commutation with the full matrix algebra and
the support laws leave precisely arbitrary old maps in the scalar
letters, rows, columns and $G_a$ (on its own slot). All remaining
definitions then force their operators. Conversely every old
$C$-module gives these structural operators. Full faithfulness over
$K$ shows that morphisms are precisely maps intertwining the old
arrows. Extensions split on $K$ and are therefore again standard on
$K$, proving (a). The three tests read all relations: unit indices,
incidence entries including each unnamed tag, and distinct rows
of each word table on first inputs. Every other entry is zero or
a copy. These are equalities already over the free $C$, by testing
on its regular module. Send each test symbol to that matrix with
relations replaced by the corresponding symbols, keeping distinct
symbols even for equal polynomials. Together with zero on structural
symbols this gives a dg substitution on $R_1$ satisfying (b),(c).
The description of objects used no dimension bound, and gives the
required image statement.

\subsection{Descent of assignments}
We verify (d). Given two reductions to the same polynomial, the
difference of their expressions in relation symbols is an identity.
Use the following list, always including zero products.
\begin{enumerate}
\item[(i)] Triple associativity of units and a basis of all identities
entirely on the line. The latter space is finite because the quiver
is acyclic.
\item[(ii)] Compare the incidences on incoming units with precomposition
by $d:p\to o$, and those on outgoing extra units with postcomposition
by $d:\rho\to t$.
\item[(iii)] Compare the reductions from opposite ends of
$b_a y_a(a-1)^\circ$ and $b_a\kappa_a A_{a-1,h}$.
\item[(iv)] For each line law compare applying it to an extra input
with first killing that input, and likewise at the extra output.
For each short constant law, constant slides included, also compare
its application to a common input with two successive incidences.
\end{enumerate}

\paragraph{Removing structural errors.}
Call the assigned value of a relation its error. Start with an
assignment on $(FX,FY)$ satisfying the list. We successively subtract
variations, which preserve all identities. By the five-level argument
we can first make all unit product errors zero. The incoming errors
in (ii) specify a single variation on the extra input and for a
constant also on the common inputs: every unit out of $p$ into
the line factors through $o$, and testing an incoming unit from $o$
on all $p\to o$ units reads its designated coordinate and annihilates
all other coordinates. Similarly the outgoing errors determine a
map to the extra output by using all $\rho\to t$ units. The entries
on the intersections agree by (iii). Extend by zero on unspecified
blocks and subtract, making \eqref{fd:inc} error-free. By (iv) the
line errors now vanish on extra inputs and have no extra outputs;
short constant errors vanish entirely since incoming common
columns span. A variable slide error is the difference of variations
at two adjacent steps on the common blocks, as $u$ acts there by
identity. Starting with zero at the first step solves these
successive differences. All further variations will be the same at
every step and on common blocks only.

From now on we can compute errors by rewriting. In fact after
homogenizing to a common length at most $n$ the difference of two
expressions for the same relation polynomial is covered by (i).
Moving padding to the right uses slides, now of zero error.
Comparing a law with its translate by one step, via a padding on
opposite ends, identifies their errors on common blocks (length
at most ten). More generally a calculation with words of unpadded
length at most $l$, external context $c'$ and laws of declared
length at most $d$ fits in $l+c'+d$ steps. Apply one law at a time
with the remaining padding at the right, sliding it where needed
and restoring it afterwards. In particular the bound does not
accumulate under successive replacements.

For a scalar letter or singleton $G_a$, denoted $Y_0$, let $E$
be the tensor product of the position matrix algebras required
to commute with it. The errors $\partial(e)$ on $eY_0-Y_0e$ for
unit generators extend to a derivation of $E$ with values in
$\Hom_k(H\otimes X,H\otimes Y)$. Indeed moving $Y_0$ through either
side of a defining product, diagonal sum or cross-position
commutation gives the product rule with zero error on the defining
law. For numerical matrix units of $E$ set
$N=\sum_i e_{i1}\partial(e_{1i})$. Differentiating
$e_{1i}e_{ab}=\delta_{ia}e_{1b}$ gives
\[
 N e_{ab}=e_{a1}\partial(e_{1b})-\partial(e_{ab})
          =e_{ab}N-\partial(e_{ab}).
\]
The uniform variation $N$ therefore removes every such commutation
error at once, without requiring long words for numerical units.
Commutation with named projection products follows successively
from their binary definitions.

For a support equation $Y_0=P_1Y_0P_2$ with error $V_0$, applying
the projections once more gives $P_1V_0P_2=0$. Commuting past the
already treated units gives $eV_0=V_0e$ since these units commute
with its supports. The variation $V_0$ kills this error while
preserving those commutations. Apply this also to rows and columns,
where no unit commutation is required. The remaining singleton
endpoint and first-input laws follow by the projection laws.
Now proceed by increasing interval length. Two split equations for
$G_J$ have the same error: refine at both cuts to three factors by
the shorter splits. Subtract that common error from $G_J$.
Its supports, $G_JP_a=G_J$ and required disjoint commutations with
units and projection products follow from the two shorter factors,
moving $P_a$ through the earlier one if necessary.

We record the mask calculation. If $V_0$ commutes with every
diagonal unit on the positions of a mask $Z$ and
$V_0=ZV_0+V_0Z$, then $V_0=0$: on each joint eigenspace the
equation reads $V_0=2\epsilon V_0$, with $\epsilon=0$ or $1$,
also conclusive in characteristic two. For the commutation error
of a scalar with $Z$, or of a disjoint $G_J$ with a table mask,
these hypotheses follow by commuting through $Zd_i=d_iZ$ and
$Z^2=Z$. Binary definitions then settle the remaining commutations
with table factors, products and $Q_{I'}$. For a scalar the row
$V_0$ of commutation errors with the inverse blocks in
\eqref{fd:stack} satisfies $V_0=R V_0 P$ and $QV_0Q=0$ by moving
the scalar past the four short laws. Thus $(PQR)V_0(PQR)=0$,
and the selected minor is invertible on the indicated subspaces
(the empty case has zero support). The intermediate names follow
from their definitions.
For the long mask law write $T'$ for the right side of
\eqref{fd:mask}. Orthogonality and idempotence reduce $(T')^2$
to $T'$ by short laws with zero error. The error on $Z-T'$
commutes with the diagonal units. Using
$Z^2-(T')^2=Z(Z-T')+(Z-T')T'$ and equality of the numerical
actions gives the same mask calculation, hence zero.
Finally normalize the extra path definitions in order: even in
$g_1(Y_0)$ the name $Y_0$ only selects a tag in $G_1$, so varying
$Y_0$ affects its left side and later definitions only.

These comparisons use at most eighteen unpadded letters: the sole
squared mask has twice nine factors, contracted by commuting and
reducing diagonal units; the other comparisons keep projections,
intervals and partial products as single letters, opening one binary
definition at a time. In particular refinement uses three interval
factors, and repeating a support uses at most twice three projections
and one variable. Even with nine padding steps the bound is below
$40$. This proves simultaneous normalization of all structural laws.

\paragraph{Reading the remaining errors.}
For an error on a test, a support or commutation deduced for its
polynomial by structural laws holds for the error itself: subtract
the two reductions as in (i). Thus unit products yield the same
scalar, row, column or full array as their encoding. For example,
entry $(h',h)$ of the error on $C_a B_a-d$ reads the old symbol
$C_{a,h'}A_{a,h}-\delta_{h'h}d$, omitting $d$ for unequal labels.
In the first two tests of \eqref{fd:encoded}, input tag zero on
$W_a$ and commutation off $W_a$ leave precisely the old extra
incidences, one per output tag. In the third test $T_{a,\kappa}$
forces first output on this slot, and all other first projections
move through $G_a$ and fix $B_{a-1}$. Thus we read a row of common
incidences. In the last test $D_a$ is idempotent by orthogonality;
the error is fixed by $D_a$ on the left and by all first projections
outside $W_a$. Its entries are exactly indexed by an unnamed output
and a common input, with the prescribed labels. This treats unnamed
constants without adding individual tests.

Let $\Lambda_{I'}$ be the error on $Q_{I'}G_{I'}$. Its input tags
on $I'$ are first, the auxiliary tag is first on both ends and the
error commutes with the full position algebras off these slots.
In the stack for $J$ split $J=J_-\sqcup I'\sqcup J_+$ in chronological
order. The assigned values of $Q_{I'}G_J$ form a column $V_0$ with
\begin{equation}\label{fd:recovery}
 (V_0)_{I'}=Y(G_{J_+})\Lambda_{I'}X(G_{J_-}),\qquad V_0=QMV_0 ,
\end{equation}
where evaluation is in the substituted diagrams, omitting empty
factors. For the first formula commute the table past the later
factor; for the second reduce $Q_{I'}S_JG_J$ in two ways by
\eqref{fd:stack}. Taking $J=I'$ forces every unused output row
to be zero. Read each assigned row on first inputs, dropping
outside identity factors. We have thereby defined an old assignment
$\psi_0$ with exactly the normalized substitution.

It remains essential that this assignment itself respect the list.
For an internal identity $\sum_j c_j v_j f_j u_j=0$ on $J$, select
in block $I_j$ of the stack the assigned row for $f_j$, the tags of
the outer words on the complementary slots, and first auxiliary tag.
The selected row equals the coefficient row of $v_jf_ju_j$ since the
table acts identically off its interval. Thus this linear combination
of rows kills $Q$, hence $V_0$ by \eqref{fd:recovery}. On first inputs
this gives $\sum_j c_jY(v_j)\psi_0(f_j)X(u_j)=0$ on the old modules.

For unit products write $[ba]$ for the prescribed product and
$r_{b,a}=ba-[ba]$, bilinearly, interpreting a zero argument as zero.
The two reductions
\[
 r_{c,b}a+r_{[cb],a}=c r_{b,a}+r_{c,[ba]}
\]
give the required assigned equality by associating the encoded
products in both orders. A chain meets at most one line vertex:
at an endpoint take one row or column index, at an internal vertex
take both, with their delta on the contracted scalar. This covers
zero products as well.

For (ii) put $A=A_{a-1,h}$ temporarily, $A_\rho=A_{a,\rho_i(\kappa)h}$,
$e_a(\kappa,h)=\kappa_a A-A_\rho$ and $A'=[Ad]$ for $d:p\to o$.
The required comparison is
\[
 (\kappa_a A-A_\rho)d+r_{A_\rho,d}
       =\kappa_a r_{A,d}+(\kappa_a A'-[A_\rho d]).
\]
Reduce $g_a(\kappa)B_{a-1}d$ using each adjacent test first and
take column $h$. Uniform constants commute past the scalar $d$;
a label projector is evaluated at the fixed input label. For unnamed
tags use the corresponding output of $D_aG_aB_{a-1}d$, with the
two terms involving $A_\rho$ zero. Extra units are read in each
tag of $G_a(a-1)^\circ d$ and $db_aG_a$ for the outgoing case.
For (iii) associating $b_a G_a(a-1)^\circ$ both ways covers the
extra input. Associating $b_a g_a(\kappa)B_{a-1}$ and commuting the
scalar $b_a$ through the selector gives
\[
 \psi_0(b_a\kappa_a)X(A_{a-1,h})=
 Y(b_a)\psi_0(e_a(\kappa,h))+\psi_0(b_aA_{a,\rho_i(\kappa)h}) .
\]
For an unnamed tag use $D_a$ instead, with the last term absent.

For (iv) write the padded law on $I'=\{a,\ldots,a+l-1\}$ as
$f=\sum_j c_j y_{j,l}\cdots y_{j,1}$. Multiply $Q_{I'}G_{I'}$
on the right by $(a-1)^\circ$ and split off the first factor of
$G_{I'}$. Its assigned row, by the first test of \eqref{fd:encoded},
gives
\[
 \psi_0(f)X((a-1)^\circ)=
 \sum_j c_jY(y_{j,l}\cdots y_{j,2})\psi_0(y_{j,1}(a-1)^\circ).
\]
Likewise multiplying on the left by $b_{a+l-1}$, commuting it past
$Q_{I'}$ and splitting at the last step gives the outgoing comparison.

\paragraph{Common inputs of short laws.}
For a short constant law on $I'=\{a,a+1\}$ at row $y$, denote
its coefficients by $c_{\lambda\kappa}$ in product order. The key
zero-error reduction is
\begin{equation}\label{fd:contraction}
 T_{a,y}Q_{I'}=\sum_{\lambda,\kappa}c_{\lambda\kappa}
              T_{a+1,\lambda}T_{a,\kappa}\Pi .
\end{equation}
Expand the two masks by \eqref{fd:mask} and group units by position.
For a tag of the auxiliary slot and a word of the two active slots
use at the corresponding positions
\[
 f_i\Big(\sum_jx_jf'_j\Big)=d_1 f'_i,\quad
 \Big(\sum_j f_j\Big)d_h=f_h,\quad
 f'_i d'_l\Big(\sum_jx'_j\Big)=\delta_{il}d'_1,\quad d_1f_h=f_h .
\]
Thus the auxiliary positions select exactly tag $y$ and give $\Pi$,
and the active positions return the selectors of the two letters.
All these are short zero-error reductions. The expanded length
is at most $3+6+6+9+3=27$, and no contractions increase it. Including
the context $G_{I'}B_{a-1}$ and the maximum declared law length
costs at most $27+2+9=38$. All other comparisons here use at most
three interval factors, two three-position selectors, two outer
letters and two named support products at once, plus nine padding
steps; the long tables are never expanded.

Multiply \eqref{fd:contraction} by $G_{I'}B_{a-1}$, move $\Pi$ into
the row, split $G_{I'}$ and interchange disjoint factors. This yields
a combination of $g_{a+1}(\lambda)g_a(\kappa)B_{a-1}$. Apply the
incoming test twice. The residual polynomial
$B_{a+1}\sum c_{\lambda\kappa}\bar\lambda\bar\kappa$ vanishes by
the short law with label projectors evaluated at the fixed label
(their binary products, sum, slides and commutations remain valid).
Column $h$ therefore gives
\[
 \psi_0(f)X(A_{a-1,h})=
 \sum_{\lambda,\kappa}c_{\lambda\kappa}
 \big(Y(\lambda_{a+1})\psi_0(e_a(\kappa,h))
 +\psi_0(e_{a+1}(\lambda,\rho_i(\kappa)h))\big).
\]
This is the last required identity.

\begin{proof}[Conclusion of Proposition~\ref{prop:substitution}]
We have verified (d), so Lemma~\ref{fd:split} applies. The paths
constructed above give \eqref{fd:two}, hence the actual dg lift and
full faithfulness by \eqref{fd:counit}. The degree-zero quiver is
acyclic and all relations have zero vertex-constant term; the arrow
ideal in the quotient is nilpotent with semisimple quotient $S$.
All vertices therefore survive, completing the proof.
\end{proof}


\section{A marked silting pair from a matrix substitution}\label{sec:marked}
As in the preceding section we use left dg modules. All tensor products
and Hom complexes over dg algebras are derived unless indicated.
Write $D=\operatorname{Hom}_k(-,k)$, $[X,Y]=\operatorname{RHom}(X,Y)$,
and $\operatorname{fib}(a)=\operatorname{cone}(a)[-1]$.
Orthogonals are taken in every degree. Following the gluing strategy of \cite{Eno} and \cite[Sections 3--5]{Tang},
we complete the link objects to a tilting generator in the three layers
before gluing. This choice supplies the complementary generator.

\paragraph{Input.}
We retain $I,S,V_v,t_{vi},K$ and the five levels of
Proposition~\ref{prop:substitution}. For clarity the properties used are:
\begin{enumerate}
\item a dg path algebra $L$ freely generated by finitely many arrows of
degrees $0,-1,-2$, with acyclic degree-zero quiver; the split basic
algebra $A=H^0 L$ retains all vertices;
\item a dg $L$-bimodule $P_L$ with $e_vP_L=V_v\otimes_S L$ as right
modules, with the tensor differential, such that
$f=P_L\otimes_L -$ is fully faithful on $\mathcal D(L)$;
\item a vertex-preserving map $K\to A$ such that on all ordinary
$A$-modules, including infinite-dimensional ones, the image of $f$
consists exactly of the modules restricting to standard diagrams.
\end{enumerate}
Each degree of $L$ is finite-dimensional, since
a word of degree $-r$ has at most $r$ negative letters.

\paragraph{Claim.}
From these data one obtains a smooth proper dg category with perfect
category $\mathcal C$, Serre equivalence $\Sigma$ and a silting
generator $u\oplus q$ such that
\[
 [u\oplus q,q]\ \text{is concentrated in degree zero},\qquad
 \Sigma^{-1}\mathcal U\subsetneq\mathcal U,\quad
 \mathcal U=\operatorname{thick}(u).
\]
In fact some $Z$ belongs to $\ {}^{\perp}\mathcal U$ but not to
$\mathcal U^\perp$.

\subsection{Three layers and a tilting completion}
Give a word of $L$ weight minus its degree and let $L_{\le h}$
denote the subcomplex of weights at most $h$ (zero for $h<0$).
On $(v,i)$ with $0\le i\le 2$ put
\[
 B((v,i),(w,j))=e_wL_{\le j-i}e_v .
\]
Composition is induced by multiplication. Order the objects first
by layer and then by the acyclic degree-zero quiver. Thus $B$ is
finite-dimensional and directed. Its normalized bar diagonal over
the vertex algebra is finite, with finite complexes of induced
projectives as terms, so $B$ is smooth and proper.
Let $B_{v,i}$ be its left representables and set
\[
 C_{v,i}=\operatorname{cone}(B_{v,i+1}\longrightarrow B_{v,i}),
 \quad I_0=\bigoplus_{\substack{v\in I\\ i=0,1}}C_{v,i}[i],
 \quad V_0=\bigoplus_{v\in I}B_{v,2}[2],\qquad A_0=I_0\oplus V_0 .
\]
Here the links are identity paths. Evaluation gives
\[
 [B_{w,j},C_{v,i}]\simeq
 e_w(L_{\le j-i}/L_{\le j-i-1})e_v ,
\]
concentrated in degree $i-j$. Consequently $[C_{w,j},C_{v,i}]$
is concentrated in degree $i-j$: in its fibre the target sits
one degree lower than the source. Also $[C_{w,j},B_{v,2}]=0$ for
$j=0$ and is concentrated in degree one for $j=1$.
Together with the degree-zero endomorphisms within layer two
these identities give $H^{\ne 0}[A_0,A_0]=0$.
The link triangles recover every representable starting from
layer two. Thus $A_0$ is a tilting generator.

Forgetting the layers gives restriction $j:\mathcal D(L)\to
\mathcal D(B)$ and left adjoint $\pi$, with
$\pi B_{v,i}=Le_v$. We check that $\pi j\to1$ is invertible.
For a dg $L$-module $M$ use the relative path resolution
\[
 0\longrightarrow\Omega\otimes_L M
 \longrightarrow L\otimes_S M\longrightarrow M\longrightarrow0,\qquad
 \Omega=\ker(L\otimes_S L\to L).
\]
Here the tensors are ordinary; differences of adjacent cuts make
$\Omega$ graded free on $\delta x=x\otimes1-1\otimes x$ for arrows $x$,
and $d\delta x=\delta(dx)$. At $(w,i)$ retain in the middle term
left words of weight at most $i$, and in the first term
$u\delta x\otimes m$ with $\operatorname{wt}(u)+
\operatorname{wt}(x)\le i$, ending at $w$. Evaluation still splits
as a complex of vector spaces. The difference
$ux\otimes m-u\otimes xm$ has a distinct leading word for each
$u,x$; removal of the last arrow stays under the cutoff. This proves
injectivity and middle exactness. The middle term is a sum of
$B_{v,0}\otimes_k e_vM$; filtering the first by the weight $r$ of
$x:v\to w$ gives quotients $B_{w,r}\otimes_k(e_vM)[r]$, since
$dx$ has weight $r-1$. These are homotopically projective also
for unbounded $M$, as every complex of vector spaces is.
Applying $\pi$ recovers the path resolution and its evaluation, as
required. An ordinary $H^0 B$-module belongs to the image of $j$
precisely when every link is invertible: the links identify the
three layers and their degree-zero actions, and gap-one boundaries
impose precisely the relations $dL^{-1}=0$.

\subsection{Two finite tests for localization}
Write $g\dashv f$ for the adjunction obtained by dualizing $P_L$
over its free right side. The two fully faithful functors $j$ and
$r=jf$ have left adjoints $\pi$ and $\sigma=g\pi$.
For each we need finite tests, i.e.\ complexes of representables
$P_1\to P_0$ or $P_2\to P_1\to P_0$ with a chosen null homotopy
of the composite. Their total objects have factors $P_i[i]$.
On applying ordinary Hom into modules in the image the resulting
rows must be exact. Conversely exactness of the two-term rows and
middle exactness of the three-term rows must imply membership in
the image on ordinary modules. The links suffice for $j$. For $r$
we add the following test, giving details because separate
injectivity and surjectivity tests cannot just be assumed to be
orthogonality conditions.

For a $K$-diagram $X$ let $J_i:X_p\to X_t$ be the matrix unit on
label $i$ into its first coordinate. At every intermediate $v$
require that the row of all units $p(i,1)\to v(i,b)$ be onto and
the column of all units $v(i,b)\to t(i,1)$ be injective, each
using separate copies of the appropriate endpoint. Require also
that the column $(J_i)_i$ be injective and the row of all units
$p(i,1)\to t(i,b)$ be onto. Finally choose a line vertex $c$:
\begin{enumerate}
\item Embed all coordinates of one $p$ simultaneously into distinct
matching coordinates of $c$, then fill each unused coordinate from
a separate copy of $p$ by one unit. Require this row onto.
\item Project matching distinct coordinates of $c$ simultaneously
onto all coordinates of one $t$, then map each unused coordinate to
the first matching coordinate of a separate $t$. Require this
column injective.
\end{enumerate}
To see sufficiency let $H_i=\operatorname{im}J_i$, taking separate
copies in direct sums. At $v$ the composite of its column with its
row is block diagonal, with entries $J_i$ by the matrix unit laws.
It identifies $X_v$ with $\bigoplus_{i,b}H_i$. The last two tests
then show, respectively, surjectivity of $X_p\to\bigoplus_i H_i$
and injectivity of the map $\bigoplus_{i,b\le t_{ti}}H_i\to X_t$
induced by the units. Indeed these latter units factor through
matching coordinates of an intermediate vertex; the other halves
of both isomorphisms were imposed already. Every remaining unit
is determined by precomposition with the indicated surjective row
and postcomposition with the indicated injective column, hence
the diagram is standard. The converse follows by coordinates.

Here is a single row exact in the middle enforcing all tests.
Write $z=z_c$ and take a large integer $\nu$. With direct sums
written additively put
\[
 D_0=6z\nu\,p+3\nu\,c+E,\qquad
 D_2=4z\nu\,t+3\nu\,c,\qquad D_1=D_0+D_2,
\]
where $E$ supplies as many other intermediate copies as the finitely
many tests need. Reserve disjoint whole copies in $D_1$ for each
target of a prescribed row and each source of a prescribed column;
use separate $p$ in $D_0$ and $t$ in $D_2$ for their other ends.
At label $i$ put $a=6z\nu$, $b=4z\nu(1+\delta_{it})$,
$d=3\nu(z+\delta_{ic})$, $c'=d+\dim E(i)$.
Complete these disjoint unit matchings to the following totals:
\[
\begin{array}{c|ccc}
 &\text{middle to }t&p\text{ to middle}&p\text{ to }t\\ \hline
 \alpha:D_0\to D_1 & c'& c'+a-b& b-c'\\
 \beta:D_1\to D_2 & d-a+b& d& a-d
\end{array}
\]
Each total dominates the fixed reservations for $\nu\gg0$:
it is at least $(z-3)\nu-\max_i\dim E(i)$. The sums use every
source in $D_0$, every target in $D_2$, and partition the slots
of $D_1$ into $\alpha$-targets and $\beta$-sources. In particular
$\beta\alpha=0$, with split exactness on every standard diagram.
Middle exactness on an arbitrary diagram supplies each original
condition since its reserved copy meets only that map.
Lift $\alpha,\beta$ to degree-zero words and use representables
for $D_i$ in layer $i$. The reversed composite of the representable
maps is zero in $A$, so the layer-two gap admits a degree $-1$
null homotopy. This yields the required total test for $r$.

\subsection{Finite roofs, including the bimodule case}
Let $U,V$ be the $L$--$B$ bimodules defining $\pi,\sigma$,
respectively. On the left these are direct sums of unshifted $Le_i$;
indeed $\sigma B_{v,j}=\bigoplus_i(Le_i)^{t_{vi}}$ by adjunction.
Write $W^*=[W,L]_L$ for $W=U,V$. For either choice one has
\[
 \ell=W\otimes_B-\dashv b=W^*\otimes_L-,
 \qquad W\otimes_B W^*\xrightarrow{\sim} L .
\]
The two right adjoints $j,r$ commute with cohomology, products and
coproducts. Write $\mathcal P$ for the total test objects.
We need three facts with an extra commuting dg action.

Allow a nonpositive dg algebra $D_0'$ with degreewise finite
cohomology as an extra right action. We may also localize on the
right, with this extra action now on the left, using
$\ell'=-\otimes_B W^*\dashv b'=-\otimes_L W$.
The tests in the two cases are
$C\boxtimes D_0'$ and $D_0'\boxtimes C^\vee$ for $C\in\mathcal P$,
where $C^\vee=[C,B]_B$ and $\boxtimes$ denotes the tensor over $k$.
Each localization preserves perfect objects. For either, say
$l$, with tests $\mathcal T$, we claim:
\begin{enumerate}
\item The perfect objects killed by $l$ are
$\operatorname{thick}(\mathcal T)$.
\item If $X$ is perfect and $Y$ has bounded-above, degreewise finite
cohomology, every map $lX\to lY$ is represented by
$X\xleftarrow{s}X'\xrightarrow{h}Y$ with
$\operatorname{cone}(s)\in\operatorname{thick}(\mathcal T)$
and $X'$ perfect.
\item Every perfect target is the image of a perfect object.
\end{enumerate}

First $\mathcal T^\perp$ is the essential image of
the right adjoint. Extra actions can be forgotten in this verification:
each test uses a regular module on the extra side, and one can check
invertibility of the localization unit on the underlying complex.
For left modules the filtration of a total test computes Hom into
a module by two or three columns. On $bN$ every row after internal
cohomology is exact, so $\ell C=0$. Conversely, for a complex
orthogonal to the tests, the middle column of a three-term row
and either column of a two-term row must be exact after internal
cohomology: no later differential can touch them. Thus all
cohomology modules belong to $\operatorname{im} b$. Finite truncation
windows belong to that image by extensions; the whole complex
does as well, by taking first homotopy inverse limits towards
$-\infty$ and then telescopes towards $+\infty$. These limits
converge on cohomology by degreewise stabilization, and the image
is closed under them. For right modules put $u_B:B\to W^*\otimes_L W$
for the bimodule unit. Orthogonality of $M$ is $M\otimes_B C=0$,
equivalently $DM\in\operatorname{im}b$. Then the dual of the
right unit is $[u_B,DM]_B$, an isomorphism by adjunction since
$\ell u_B$ is invertible. For the converse use
$C^\vee\otimes_B W^*\simeq[\ell C,L]_L=0$.

Starting from $Y_0=Y$ form triangles $A_n\to Y_n\to Y_{n+1}\to$
evaluating bases of $\operatorname{Hom}(T[i],Y_n)$,
$T\in\mathcal T$, $|i|\le n$. These sums are finite by perfection
of $T$ and degreewise finiteness. Every map from a shifted test
into the telescope vanishes by compactness and the evaluation
step. Each transition becomes an isomorphism under $l$. The
telescope is therefore the localization of $Y$ in the image of
the right adjoint. In particular
\[
 \operatorname{Hom}(lX,lY)=\varinjlim_n\operatorname{Hom}(X,Y_n)
 \qquad(X\text{ perfect}).
\]
To lower a representative by one stage replace its source by the
fibre of its composite with $Y_{n+1}\to A_n[1]$.
This proves (2) by iteration and the octahedral axiom.
If $Y$ is perfect and $lY=0$, the identity is killed at a finite
stage. The cone of $Y\to Y_n$ then contains $Y[1]$ as a summand,
proving (1).

For (3) consider first left localization. Its perfect image is closed
under cones by (2). Tensoring with any indecomposable regular right
summand $D_a$ of $D_0'$ we see all $Le_v\boxtimes D_a$ in the
image. For $\pi$ this is immediate. For $\sigma$ use first the row
$p$ giving $L$, then remove the $z_v$ copies of $L$ from the row
$v\ne p$ by a split inclusion, then remove those $Le_v$, $v\ne p$,
from $L$. Here removal is by taking a cone, not by assuming
closure of the image under retracts.

These objects suffice without further retracts. In
$J=L\otimes_k (D_0')^{\rm op}$ the corresponding degree-zero
corners of $H^0J$ are tensor products of two local rings, the first
with residue $k$; the sum of the two radical ideals is nilpotent
with division-ring quotient. Thus all indecomposable regular
summands have been reached. With $\bar J=H^0J/\operatorname{rad}H^0J$
and $Y$ perfect, the total dimension of $H^*(\bar J\otimes_J Y)$ is
finite. For the highest cohomology degree $h$ of a nonzero $Y$,
\[
 H^h(\bar J\otimes_J Y)=\bar J\otimes_{H^0J}H^hY\ne0 .
\]
Indeed the nonpositive bar resolution preserves upper bounds, so
one can truncate to the top cohomology and use ordinary tensor and
Nakayama's lemma. Lift a projective cover of $H^hY$ to
$P[-h]\to Y$ using the regular summands: on these summands
$\operatorname{Hom}(P,Y[h])=\operatorname{Hom}_{H^0J}(H^0P,H^hY)$.
Reduction of this map is an isomorphism at the top and has
source concentrated there. Its cone has smaller total reduced
cohomology, proving the claim by induction. Finally right localization
on perfect objects is dual to left localization:
\[
 (M\otimes_B W^*)^\vee\simeq W\otimes_B M^\vee
\]
using projective duality over the tensor product with the extra
algebra. This is biduality for $W$ on the free generator and extends
by thick closure. Thus (3) holds also on the right.

\subsection{Correcting the lift and checking the actual counit}
We construct a perfect $B$-bimodule $X$ and functors
$G=X\otimes_B-\dashv F$ such that
\[
 \pi G\simeq\sigma,\qquad Fj\simeq r,\qquad
 \varepsilon_{jN}:GFjN\xrightarrow{\sim}jN
\]
for the actual counit $\varepsilon$. A module perfect on one side
remains perfect with an additional commuting $B$-action: tensor
with a finite diagonal resolution of the smooth algebra $B$ over
the extra side. By (3) lift $V$ to a perfect $B$-bimodule $X_0$
with $U\otimes_B X_0\simeq V$. For $\Phi=-\otimes_B V^*$ take
the fibre triangle of $B$--$L$ bimodules
\[
 N\longrightarrow\Phi X_0\xrightarrow{\alpha}U^*\longrightarrow N[1],
\]
where $\alpha$ is adjoint to
$U\otimes_B\Phi X_0\simeq V\otimes_B V^*\xrightarrow{\sim}L$.
Both terms of $\alpha$ are right $L$-perfect and hence bimodule-perfect.
As $\pi\alpha$ is invertible, (1) gives
$N\in\operatorname{thick}(I_0\boxtimes L)$.

Use $E_0=[I_0,I_0]_B^{\rm op}$ with its nonpositive model by
truncation, and put $N'=[I_0,N]_B$,
$W_0=[I_0,X_0]_B$. Then $N'$ is perfect over
$E_0\otimes_k L^{\rm op}$ and
$I_0\otimes_{E_0}N'\xrightarrow{\sim}N$ by evaluation;
both assertions follow on $I_0\boxtimes L$ and then on its thick
closure. Since $[I_0,U^*]_B=[\pi I_0,L]_L=0$, the fibre triangle
identifies
\[
 N'\xrightarrow{\sim}W_0\otimes_B V^* .
\]
Commutation of Hom and tensor here follows by perfection of $I_0$.
The complex $W_0$ has finite total cohomology by properness of $B$;
it need not be bimodule-perfect. Use (3) for right localization
with $V$ to lift $N'$, and (2) to lift the displayed isomorphism
as a roof. The middle object gives a perfect $E_0$--$B$
bimodule $M$ with a map $M\to W_0$ inducing the required isomorphism
after right localization. Set
\[
 X=\operatorname{cone}\big(I_0\otimes_{E_0}M\longrightarrow X_0\big)
\]
by adjunction. This is bimodule-perfect by checking the free
generator on the source. It retains $\pi G\simeq\sigma$ since
$\pi I_0=0$. Applying $\Phi$ gives precisely the map
$N\to\Phi X_0$ by the evaluation isomorphism, hence $\Phi X\simeq U^*$.
Taking right adjoints now gives $Fj\simeq r$ and consequently
$GFj\simeq j$. To verify the particular counit, compose
$\pi\varepsilon_{jN}$ with the counit $\pi jN\to N$.
The result is the counit of $\pi G\dashv Fj$, hence invertible
because $r$ is fully faithful. Both original terms belong to
$\operatorname{im}j$, where $\pi$ reflects isomorphisms.
This proves the assertion for $\varepsilon_{jN}$ itself.

In $\mathcal D_0=\operatorname{per}B$ put
$\mathcal K=\operatorname{thick}(I_0)$ and
$\mathcal R=\mathcal K^\perp$. Our tests identify
$\mathcal R=j\mathcal D_{\rm fd}(L)$: for $j$ both finiteness
directions follow by evaluating its three copies, and finite
total cohomology implies perfection over a smooth proper algebra
by tensoring its diagonal. Further
$\ {}^\perp\mathcal R=\mathcal K$. Indeed for perfect $Y$ with
$\pi Y\ne0$, a simple quotient of the highest nonzero cohomology
of $\pi Y$ gives a nonzero map to a shifted simple. By adjunction
$Y$ then maps nontrivially into $\mathcal R$. If $\pi Y=0$ use
(1). The functor $F$ preserves $\mathcal R$ and misses every
restricted simple there, because for nonzero $M$ each nonzero
cohomology layer of $fM$ has all the labels. We have obtained
\[
 F\mathcal R\subsetneq\mathcal R,\qquad
 \varepsilon|_{\mathcal R}\text{ invertible},\qquad
 G\mathcal K\subseteq\mathcal K ,
\]
the last statement by adjunction and the double orthogonal identity.

\subsection{Gluing and the strict inclusion}
Write $\mathbb S$ for the Serre equivalence of $\mathcal D_0$.
It exists because finite total cohomology and perfection agree:
projective duality followed by field duality gives the equivalence,
with the Serre pairing first on representables and then on their
thick closure. The same reasoning works for the smooth proper
algebra below. Adjoints between these perfect categories given by
perfect kernels again have perfect kernels, by one-sided duality
and smoothness of the factors.

Set $H=\mathbb S^{-1}F\mathbb S\dashv G$ and use the unit
$\eta:1\to GH$ for this adjunction. In the identifications
\[
 [GHX,Y]=[HX,FY]=[X,GFY],
\]
precomposition by $\eta_X$ becomes postcomposition by
$\varepsilon_Y$: for $a:HX\to FY$ both resulting maps are
$\varepsilon_Y\,G(a)\eta_X$. Taking $Y\in\mathcal R$ gives
$\operatorname{cone}(\eta_X)\in\mathcal K$ for all $X$.
In what follows $G$ is replaced by $G[\tau]$ and $F,H$ by
$F[-\tau],H[-\tau]$, respectively, without changing
these conclusions or strictness of the image in $\mathcal R$.

Glue two copies of $B$ by the kernel $M=\mathbb S^{-1}\oplus G$:
\[
 \Omega=\begin{pmatrix} B&0\\ M&B\end{pmatrix},\qquad
 \mathcal C=\operatorname{per}\Omega .
\]
Choose homotopically flat bimodule models. This algebra is proper
and smooth: over $B'=B\times B$ the diagonal has the two-term
resolution
\[
 \Omega\otimes_{B'}M\otimes_{B'}\Omega\longrightarrow
 \Omega\otimes_{B'}\Omega\longrightarrow\Omega ,
\]
by cut differences and multiplication, since $M\otimes_{B'}M=0$.
Both terms are induced from perfect $B'$-bimodules.
Write an object as $Z=(U_1,U_2,c=(a,b):MU_1\to U_2)$ and define
\[
 sX=(X,0),\quad tX=(0,X),\quad iX=(X,MX,1),\quad
 \mathcal L X=(X,\mathbb S^{-1}X,(1,0)).
\]
From the presentation $t(MU_1)\to iU_1\oplus tU_2\to Z$
with components inclusion and $-c$, we obtain
\begin{align*}
 [Z,Z']_\Omega&=\operatorname{fib}\big(
 [U_1,U_1']\oplus[U_2,U_2']\xrightarrow{(x,y)\mapsto c'Mx-yc}
 [MU_1,U_2']\big),\\
 [\mathcal LX,Z]_\Omega&=\operatorname{fib}\big(
 [X,U_1]\xrightarrow{bG(-)}[GX,U_2]\big),\\
 [Z,\mathcal LX]_\Omega&=\operatorname{fib}\big(
 [U_2,\mathbb S^{-1}X]\xrightarrow{(-)b}[GU_1,\mathbb S^{-1}X]\big).
\end{align*}
The second formula cancels an identity summand and the third uses
full faithfulness of $\mathbb S^{-1}$ to do so.

Take
\[
 u=\mathcal L A_0\oplus s(\mathbb S I_0),\qquad
 q=s(\mathbb S V_0),\qquad \mathcal U=\operatorname{thick}(u).
\]
Both $[\mathcal L A_0,s(\mathbb S A_0)]_\Omega$ and
$[s(\mathbb S A_0),s(\mathbb S A_0)]_\Omega$ are concentrated in
degree zero, by the tilting property of $A_0$ and Serre duality.
For target $\mathcal L A_0$ the only extra terms in the fibres are
$[GX,\mathbb S^{-1}A_0][-1]$, for $X=A_0,\mathbb S A_0$;
choose $\tau\ll0$ so both are nonpositive in cohomology.
The triangle
$t\mathbb S^{-1}X\to\mathcal LX\to sX\to$
shows generation of $\mathcal C$ by $u\oplus q$ and also
$t\mathcal K\subseteq\mathcal U$. This proves the silting and
complementary assertions.

Let $\Lambda=\Sigma^{-1}$ denote inverse Serre on $\mathcal C$.
Coordinate adjunction gives $\Lambda s(\mathbb SY)=iY$.
Thus $\Lambda s(\mathbb S I_0)\in\mathcal U$ by
$tGI_0\to iI_0\to\mathcal L I_0\to$ and $G I_0\in\mathcal K$.
For $W=\mathbb S^{-1}X$ the right adjoint to second evaluation is
\[
 r_2W=(\mathbb SW\oplus FW,W,
       (\operatorname{ev}_{\mathbb S^{-1}}\operatorname{pr}_1,
        \operatorname{ev}_{G}\operatorname{pr}_2)).
\]
Indeed the first summand of the Hom fibre maps isomorphically
onto $[MU_1,W]$. Hence $\Lambda r_2W=tX'$ for $X'=\mathbb S^{-1}W$.
Apply $\Lambda$ to the triangle
$\mathcal LX\to r_2W\to s(FW)\to$ to get
\[
 \Lambda\mathcal LX\longrightarrow tX'
 \xrightarrow{(0,\eta_{X'})} i(HX')\longrightarrow.
\]
To identify the middle arrow, on Hom from $Z$ the projection
$r_2W\to s(FW)$ sends $y:U_2\to W$ to the adjoint of $yb$.
Under the Serre pairings the transpose sends $x:HX'\to U_1$
to $b\,G(x)\eta_{X'}$: this is the adjunction
$H\dashv G$ obtained by transporting $G\dashv F$ through Serre
duality. Yoneda gives the stated arrow. Factoring it through
$tGHX'$ gives cones $t\operatorname{cone}(\eta_{X'})$ and
$\mathcal L HX'$, both in $\mathcal U$. Thus
$\Lambda\mathcal U\subseteq\mathcal U$.

Finally take $Y\in\mathcal R\setminus F\mathcal R$ and set
$Z=(Y,GY,(0,1))$. The last Hom fibre above vanishes for this
$Z$, and $[Z,s(\mathbb S I_0)]_\Omega=D[I_0,Y]=0$.
If $Z$ were also right orthogonal to $\mathcal U$, testing against
$tI_0$ would give $GY\in\mathcal R$. The second fibre for every
$X$ would then identify $[X,Y]\to [X,FGY]$ induced by the unit
as an isomorphism. Thus $Y\simeq FGY$, a contradiction.
As $(\Lambda\mathcal U)^\perp={}^{\perp}\mathcal U$ this proves
strictness and furnishes the promised witness.


\section{Ordinary completion and mutation}\label{sec:comparison}

Complexes are cohomological:
$H^i(V[t])=H^{i+t}(V)$.
For a proper enhanced category, $\RHom(X,Y)$ denotes its derived
Hom complex over $k$. We write $D=\Hom_k(-,k)$.
The symbols $\thick$ and $\Loc$ denote closure under finite triangles
and summands, and under triangles and arbitrary coproducts,
respectively. Orthogonals include all integer shifts.

A silting generator $c$ satisfies $\thick(c)=\C$ and
$\Hom(c,c[i])=0$ for $i>0$.
A tilting generator satisfies the same generation condition and
$\Hom(c,c[i])=0$ for every $i\ne0$.
We use \emph{partial tilting} only for the latter vanishing condition,
without a generation assertion.

Except in the explicit left-module realization of an attachment and in
the three-layer calculation, modules over an endomorphism algebra are
right modules, with action by precomposition. Multiplication in
$\End(P)$ is composition. If the enhanced endomorphism algebra of
a partial tilting object is not strictly ordinary, its standard
truncation zigzag identifies it with its degree-zero cohomology algebra.
Explicitly, this is
$E\leftarrow\tau_{\leq0}E\to H^0(E)$, with both arrows
quasi-isomorphisms. The generator equivalence is the enhanced
Morita construction of \cite[Theorem 3.8(b) and Lemma 3.10]{Keller}.
All module identifications below are made through this dg Morita
equivalence. This is a derived identification, not an assumption that
an arbitrary dg endomorphism complex has zero differential.

\begin{lemma}\label[lemma]{lem:comparison}
Let $\C$ be proper with Serre autoequivalence $S$, and put $\LL=S^{-1}$.
Let $P$ be partial tilting and assume $\LL P\in\thick(P)$.
Set $A=\End(P)$. For every $X\in\C$, the composition comparison is a
natural isomorphism
\begin{equation}\label{eq:comparison}
\RHom_\C(X,P)\iso
\RHom_A\bigl(\RHom_\C(P,X),A\bigr).
\end{equation}
Both sides carry the left $A$-action by postcomposition;
the comparison is an isomorphism of left $A$-modules.
In particular, if $\RHom_\C(P,X)$ is concentrated in degree zero,
then $\RHom_\C(X,P)$ has no negative cohomology.
\end{lemma}

\begin{proof}
Let $F:\per A\longrightarrow\thick(P)$ be the enhanced equivalence
which sends $A$ to $P$, and put $K=F^{-1}(\LL P)$.
The assumption on $\LL P$ makes $K$ perfect. Serre duality identifies
\begin{equation}\label{eq:DA}
\RHom_A(K,A)\iso\RHom_\C(\LL P,P)\iso DA
\end{equation}
as left $A$-modules. Indeed, postcomposition by $a\in A$ corresponds
to the usual left action $(a\lambda)(b)=\lambda(ba)$ on $DA$.

For $N=\RHom_\C(P,X)$, perfection of $K$ and evaluation give
\begin{align}
N\ot_A DA
&\iso\RHom_A(K,N) \notag\\
&\iso\RHom_\C(\LL P,X)
\iso D\RHom_\C(X,P).\label{eq:evaluation}
\end{align}
The middle evaluation isomorphism holds first for $K=A$ and then for
every perfect $K$ by thick closure in that argument. It imposes no
condition that $X$ belong to $\thick(P)$.
Dualizing and using properness yields
\[
\RHom_\C(X,P)
\iso D(N\ot_A DA)
\iso\RHom_A(N,DDA)
\iso\RHom_A(N,A).
\]
The tensor-dual identity can also be computed using a bounded-above
resolution by finitely generated projectives. In particular, neither
finite global dimension of $A$ nor perfection of $N$ is required.

We record why this is the composition comparison.
For compatible-degree morphisms
$n:P\to X$, $\alpha:\LL P\to P$ and $x:X\to P$,
evaluation sends $n\otimes\alpha$ to $n\alpha$.
Its Serre pairing with $x$ is
\[
\operatorname{tr}(xn\alpha)=\langle\alpha,xn\rangle.
\]
Choose a chain representative of the Serre trace
$\RHom_\C(\LL P,P)\to k$. Before passing to the ordinary endomorphism
algebra, the trilinear pairing $x,n,\alpha\mapsto\operatorname{tr}(xn\alpha)$
is balanced over the dg endomorphism algebra of $P$, by associativity of
composition. Using cofibrant resolutions for the tensor, this pairing
is the composite of evaluation and the Serre pairing. Transport along
the quasi-isomorphisms from the nonpositive truncation of the dg
endomorphism algebra to $A$ gives \eqref{eq:evaluation}. Its adjoint
is the composition comparison $x\mapsto(n\mapsto xn)$ under
\eqref{eq:DA}.
Finally, a derived Hom from an ordinary module to an ordinary
module has no negative cohomology, proving the last assertion.
\end{proof}

\subsection{Relative ordinary completion}\label{sec:completion}

We prove \cref{thm:completion}. Throughout this section
$\U=\thick(u)$ and \eqref{eq:relative} holds.

\subsubsection{The representable source attachment}

Adjoin an exceptional object $v$ to $\C$ so that, for every old object
$X\in\C$,
\begin{equation}\label{eq:source}
\RHom(v,X)\iso\RHom(u,X),\qquad
\RHom(X,v)=0,\qquad \RHom(v,v)\iso k,
\end{equation}
the first identification being natural in $X$.
For an explicit realization, write $\C=\per E$ using left dg modules,
put $M=\RHom_E(u,E)$, and form the triangular dg algebra
\[
E^+=
\begin{pmatrix}E&0\\ M&k\end{pmatrix}.
\]
The old category embeds by $E^+e_1\ot_E-$, and $v=E^+e_2$ has
\eqref{eq:source}. Perfection of $u$ gives
$M\ot_E X\iso\RHom_E(u,X)$. The graph module $M$ is perfect;
the two-term relative diagonal resolution of this triangular gluing
therefore proves smoothness; see also
\cite[Theorem 3.24]{LS}. Properness follows from
\eqref{eq:source} and properness of the old category.
The new category $\C^+$ is generated by $\C$ and $v$.

Put $w=v[1]$. For $X=u,q$, set
$m_X=\dim_k\Hom(u,X)$.
Choose a basis of
$\Hom(w,X[1])=\Hom(u,X)$ and form the evaluation triangle
\begin{equation}\label{eq:extension}
X\xrightarrow{\alpha_X}E_X\longrightarrow w^{m_X}
\xrightarrow{\epsilon_X}X[1].
\end{equation}
Define
\[
u^+=E_u\oplus w,\qquad q^+=E_q,\qquad c^+=u^+\oplus q^+.
\]
Only the two indicated cone choices are used; functorial cones on all
of $\C$ are unnecessary.
The triangles recover $u,q,v$ from $c^+$, and give
\begin{equation}\label{eq:markedplus}
\thick(c^+)=\C^+,\qquad
\thick(u^+)=\thick(\U,v)=:\U^+.
\end{equation}

\subsubsection{The four Hom calculations and the preserved invariant}

For $X,Y\in\{u,q\}$, semiorthogonality in \eqref{eq:source} gives
\begin{equation}\label{eq:oldnew}
\RHom(X,E_Y)\iso\RHom(X,Y),\qquad
\RHom(E_X,w)\iso k^{m_X},
\end{equation}
where the second complex is in degree zero.
Also
\begin{equation}\label{eq:wold}
\Hom(w,X[i])=\Hom(u,X[i-1]).
\end{equation}
On applying $\RHom(w,-)$ to \eqref{eq:extension}, the connecting
map $k^{m_X}\to\Hom(w,X[1])$ is the chosen basis isomorphism.
Consequently
\begin{equation}\label{eq:wnew}
\Hom(w,E_X[i])=
\begin{cases}
\Hom(u,X[i-1]),&i\leq0,\\
0,&i>0.
\end{cases}
\end{equation}
At $i=0$ one uses injectivity, as well as surjectivity, of the
basis map; there is no additional kernel term.
Applying $\RHom(-,E_Y)$ to \eqref{eq:extension} and using
\eqref{eq:oldnew}--\eqref{eq:wnew} shows
$\Hom(E_X,E_Y[i])=0$ for $i>0$.
Thus $c^+$ is silting, with generation already proved in
\eqref{eq:markedplus}.

Because $\RHom(u,q)$ is concentrated in degree zero,
\eqref{eq:wold} and the basis isomorphism imply
\begin{equation}\label{eq:wqzero}
\RHom(w,E_q)=0.
\end{equation}
Applying $\RHom(-,E_q)$ to \eqref{eq:extension} now yields
\[
\RHom(E_X,E_q)\iso\RHom(X,E_q)\iso\RHom(X,q).
\]
Together with \eqref{eq:wqzero}, this proves the exact induction
invariant
\begin{equation}\label{eq:invariantplus}
\RHom(c^+,q^+)\in D^{[0,0]}(k).
\end{equation}

\subsubsection{One fewer negative self-Hom degree}

Suppose $d\geq1$ and $\RHom(u,u)$ has cohomology in $[-d,0]$.
By \eqref{eq:wnew}, $\RHom(w,E_u)$ has cohomology in $[1-d,0]$;
the other blocks involving $w$ are in degree zero.
Applying $\RHom(-,E_u)$ to the triangle for $u$ shows that
$\RHom(E_u,E_u)$ vanishes below $-d$ and above zero.
Its degree $-d$ part is the kernel of the connecting map
\begin{equation}\label{eq:bottom}
\Hom(u,E_u[-d])\longrightarrow
\Hom(w^{m_u},E_u[1-d]).
\end{equation}
Via $\alpha_u$, its two terms identify with
$\Hom(u,u[-d])$ and $\Hom(v^{m_u},u[-d])$.
The second identification is valid also when $d=1$, by the
degree-zero case of \eqref{eq:wnew}.
If $g_1,\ldots,g_{m_u}$ is the chosen basis of $\End(u)$, the map
\eqref{eq:bottom} is, up to a common triangle sign,
\[
f\longmapsto(fg_1,\ldots,fg_{m_u}).
\]
It is injective because $1_u$ is a linear combination of the $g_j$.
Hence
\begin{equation}\label{eq:amplitude}
\Hom(u^+,u^+[i])=0\qquad\text{unless }1-d\leq i\leq0.
\end{equation}
This decreases the marked self-Hom amplitude.

\subsubsection{Preserving inverse Serre and strictness}

Let $\rho:v\to u$ correspond to $1_u$ under \eqref{eq:source}, and put
$v_-=\fib(\rho)$. Naturality gives
\[
\RHom(v_-,X)=0\qquad(X\in\C).
\]
The defining triangle also gives
$\RHom(v_-,v)\iso k$ and $\RHom(v_-,v_-)\iso k$.
Thus $v_-$ is exceptional,
$v_-\in\U^+$, and $\C^+=\thick(\C,v_-)$.
In particular,
\begin{equation}\label{eq:leftorth}
{}^\perp\C=\thick(v_-)\quad\text{inside }\C^+.
\end{equation}
To see the reverse inclusion explicitly, take a finite coevaluation
of an object of $ {}^\perp\C$ into shifts of $v_-$.
Its cone is left orthogonal both to $v_-$ and to $\C$, hence to a
generator of $\C^+$, and is zero.

Write $\LL^+$ for inverse Serre on $\C^+$. For $X\in\U$ and
old $Y\in\C$, Serre duality supplies natural isomorphisms
\[
\RHom(\LL^+X,Y)\iso D\RHom(Y,X)
\iso\RHom(\LL X,Y).
\]
The element corresponding to $1_{\LL X}$ defines an actual morphism
$\LL^+X\to\LL X$. Naturality places its cone in
$ {}^\perp\C=\thick(v_-)$.
Since $\LL X\in\U$ and $v_-\in\U^+$, it follows that
$\LL^+X\in\U^+$.
Likewise, old-to-$v$ orthogonality implies
$\LL^+v\in{}^\perp\C\subseteq\U^+$.
By thick closure,
\begin{equation}\label{eq:serreplus}
\LL^+\U^+\subseteq\U^+.
\end{equation}

If $Z\in{}^\perp\U\setminus\U^\perp$, its maps to old $\U$
and to $v$ all vanish. A nonzero old map from a shift of an object
of $\U$ to $Z$ remains nonzero under the fully faithful embedding.
Thus $Z\in{}^\perp\U^+\setminus(\U^+)^\perp$.
Equality in \eqref{eq:serreplus} would identify these two
orthogonals by Serre duality, a contradiction.

\subsubsection{Termination and ordinariness}

Iterating the preceding construction at most $d$ times gives a
partial tilting marked object $P=u_d$, a complement $Q=q_d$,
and a silting generator $P\oplus Q$.
The invariant \eqref{eq:invariantplus} ensures that
$\RHom(P,Q)$ and $\RHom(Q,Q)$ are ordinary, while
$\LL_dP\in\thick(P)$ follows from \eqref{eq:serreplus}.
By \cref{lem:comparison}, $\RHom(Q,P)$ has no negative cohomology;
silting gives no positive cohomology. All four blocks are therefore
in degree zero. Generation has been retained at every step.

Properness makes $\End(P\oplus Q)$ finite-dimensional.
Smoothness passes through the finite perfect triangular gluings
and through the dg Morita equivalence given by this generator.
The latter invariance is \cite[Theorem 3.17]{LS}.
An ordinary finite-dimensional homologically smooth algebra has
finite global dimension: its diagonal is a retract of a finite
complex built from finite projective bimodules, and tensoring this
complex with a module gives a uniform finite projective-dimension
bound. Over a field the terms are projective on the remaining side.
This implication does not require that the field be perfect.
The proof of \cref{thm:completion} is complete.

\subsection{Ordinary tilting at every step}\label{sec:mutation}

In this and the next section, the ambient smooth proper category is
fixed. Let $P$ be partial tilting with $\LL P\in\thick(P)$.

\begin{lemma}\label[lemma]{lem:mutation}
Suppose $T=P\oplus X$ is a tilting generator. Let
$f:P_0\to X$ be a right $\add(P)$-approximation and complete it to
a triangle
\begin{equation}\label{eq:mutation}
X'\xrightarrow{a}P_0\xrightarrow{f}X\longrightarrow X'[1].
\end{equation}
Then $P\oplus X'$ is a tilting generator.
\end{lemma}

\begin{proof}
Applying $\RHom(P,-)$ gives the fibre of a map of degree-zero
complexes. Its possible degree-one cohomology is the cokernel of
$\Hom(P,f)$, which vanishes by the approximation property.
Thus $\RHom(P,X')$ is concentrated in degree zero.
By \cref{lem:comparison}, $\RHom(X',P)$ has no negative cohomology.
Applying $\RHom(-,P)$ to \eqref{eq:mutation} also shows that it
has no positive cohomology. Hence both cross blocks are ordinary.

Applying $\RHom(-,X)$ to \eqref{eq:mutation} shows that
\begin{equation}\label{eq:twodegrees}
\Hom(X',X[j])=0\qquad(j\notin\{-1,0\}).
\end{equation}
The long exact sequence obtained by applying $\Hom(X',-)$ contains
\[
\Hom(X',X[i-1])\longrightarrow\Hom(X',X'[i])
\longrightarrow\Hom(X',P_0[i]).
\]
For $i<0$ or $i>1$, both outside terms vanish, using
\eqref{eq:twodegrees} and the cross block already proved.
For $i=1$, it remains to show that
$\Hom(X',P_0)\to\Hom(X',X)$ is onto.
Every $g:X'\to X$ has the form $ha$ for some $h:P_0\to X$,
because $\Hom(X,X[1])=0$.
The approximation property writes $h=fb$ for some $b:P_0\to P_0$.
Then $g=f(ba)$ lies in the required image.
This kills the remaining degree-one self-Hom.

Finally, \eqref{eq:mutation} recovers $X$ from $P$ and $X'$,
so $P\oplus X'$ generates.
\end{proof}

Properness ensures the existence of a finite right
$\add(P)$-approximation: take the evaluation from finitely many
copies of $P$ using a $k$-basis of $\Hom(P,X)$.
No minimality of this approximation is required.
Starting with $X_0=Q$, \cref{lem:mutation} therefore proves that
every $T_n=P\oplus X_n$ in \eqref{eq:recursion} is tilting.
Let
\begin{equation}\label{eq:Bn}
B_n=\End(T_n).
\end{equation}
Each $B_n$ is ordinary and finite-dimensional, and dg Morita
equivalence identifies its perfect category with the fixed ambient
category. Smoothness gives finite global dimension as above.
Consequently $\per B_n=\Db(\modu B_n)$, and all the $B_n$ are
derived equivalent in the sense required in Question 13.41. Field duality
gives the corresponding equivalences for finite left modules.



\section{Global dimension in the fixed class}\label{sec:growth}
Identify \(\C=\per\Gamma\), with \(P\oplus Q\) the decomposition
of the right regular module. Set \(d=\gldim\Gamma\).
The Serre functor sends finite projectives to finite injectives:
it is \(-\otimes D\Gamma\) on projective complexes. Let \(R^\bullet\)
be a minimal projective resolution of the injective \(SP\), concentrated
in degrees \(-d,\ldots,0\), padding with zero terms as necessary. At
least one term has a summand outside \(\add P\), since otherwise
\(SP\in\thick(P)\); this together with
\(S^{-1}\thick(P)\subseteq\thick(P)\) would force equality.
Put
\[
 c=\max\{r\in\{0,\ldots,d\}:R^{-r}\notin\add P\}.
\]

\begin{lemma}\label[lemma]{lem:finiteheight}
For \(n+c\ge d\), the largest degree in
\(\Hom(SP,X_n[t])\ne0\) is \(n+c\).
\end{lemma}
\begin{proof}
In the original \(\Gamma\)-projective coordinates,
\(X_n\) has a representative
\[
 (P_{n-1}\longrightarrow P_{n-2}\longrightarrow\cdots
       \longrightarrow P_0\longrightarrow Q)
\]
in degrees \(0,\ldots,n\). Indeed \(X_0=Q\), and a morphism from
the projective \(P_n\) to this bounded projective representative
is represented by a chain map. Taking its fibre adds the new
degree-zero term and shifts the old terms up by one. All terms
short of degree \(n\) belong to \(\add P\).

Let \(U=R^{\ge -c}\) be the brutal truncation (a subcomplex)
and \(V=R^\bullet/U\). Every term of \(V\) belongs to \(\add P\).
Each term at degree \(-r\), considered as a separate complex, is
a sum of summands of \(P[r]\); since
\(\Hom(P,X_n[t])=0\) for \(t\ne0\), the finite term filtration
gives \(\Hom(V,X_n[t])=0\) for \(t>d\).
On the other hand, the usual Hom complex from \(U\) to the above
representative of \(X_n\) ends at degree \(n+c\) with
\(\Hom_\Gamma(R^{-c},Q)\).

Choose an indecomposable summand \(F\) of \(R^{-c}\) not in
\(\add P\). Since \(R^{-c}\) is a finite projective, \(F\) occurs
as a summand of \(Q\), up to isomorphism. In the last Hom term use
the projection to \(F\) followed by the inclusion into \(Q\).
This element is not a boundary. Indeed, the two parts of a boundary
factor respectively through the differential of \(R^\bullet\),
which lies in the categorical radical of projectives, and through
\(P_0\) (the second part is absent when \(n=0\)). After restricting
to \(F\) and projecting back onto \(F\), both parts lie in
\(\rad\End_\Gamma(F)\). For the part through \(P_0\) this follows
because a unit factorization would split \(F\) off an object of
\(\add P\). The selected element restricts to \(1_F\).
Thus \(\Hom(U,X_n[n+c])\ne0\) and
\(\Hom(U,X_n[t])=0\) for \(t>n+c\). Applying
\(\Hom(-,X_n[t])\) to \(U\to SP\to V\to U[1]\), the group
at \(t=n+c\) maps onto the nonzero group for \(U\), since the
obstruction lies in \(\Hom(V,X_n[n+c+1])=0\). The same exact
sequence gives vanishing for \(t>n+c\).
\end{proof}

\begin{lemma}\label[lemma]{lem:topExt}
If \(B\) is a finite-dimensional algebra of finite global dimension
\(g\), then
\[
 g=\max\{t:\Ext^t_B(DB,B)\ne0\}.
\]
\end{lemma}
\begin{proof}
For a nonzero finite module \(M\) of projective dimension \(r\), the
last differential in its minimal resolution lies in the radical of
finite projectives. Projective duality preserves this radical, so the
last cokernel after applying \(\Hom_B(-,B)\) is nonzero:
\(\Ext^r_B(M,B)\ne0\). Consequently the injective dimension of the
left regular module is its left global dimension. Left and right
global dimensions agree; duality identifies the former injective
dimension with the projective dimension of the right module \(DB\).
The preceding top-Ext argument applies to \(DB\).
\end{proof}

\begin{proof}[Proof of \cref{thm:growth}]
Under the equivalence determined by \(T_n=P\oplus X_n\),
\(ST_n\) goes to \(DB_n\). Thus \cref{lem:topExt} computes
\(\gldim B_n\) as the largest \(t\) for which \(\Hom(ST_n,T_n[t])\)
is nonzero. For \(n+c\ge d\) the summand
\(\Hom(SP,X_n[n+c])\) gives the lower bound \(n+c\).

For the upper bound, \(\Hom(SP,P[t])=0\) for \(t>d\), and
\cref{lem:finiteheight} controls \(\Hom(SP,X_n[t])\).
The finite term filtration of \(SX_n\) has factors from
\(\add(SP)[-i]\), \(0\le i<n\), and \(SQ[-n]\).
For the former factors the degree \(t\) test is a summand of a finite
direct sum of copies of \(\Hom(SP,T_n[t+i])\). It vanishes if
\(t>n+c\).
For the latter factor the test is \(\Hom(SQ,T_n[t+n])\).
The original projective representative of \(T_n\) has terms in
degrees \(0,\ldots,n\); since \(SQ\) is a module of projective
dimension at most \(d\), that test vanishes for \(t>d\), by filtering
along the terms of \(T_n\). Exactness along these finite triangles
proves vanishing for \(\Hom(SX_n,T_n[t])\) when \(t>n+c\).
Hence \(\gldim B_n=n+c\) for every \(n\ge d-c\).
\end{proof}


\section{Proof of the main theorem}
\begin{proof}[Proof of \cref{thm:main}]
Fix the field \(k\). The matrix substitution of
\cref{prop:substitution} and the construction in \cref{sec:marked}
give a smooth proper enhanced category and a marked silting
generator \(u\oplus q\). Its Hom complex into \(q\) is concentrated
in degree zero. Its marked thick subcategory is stable under the
inverse Serre functor, and it has a witness in its left, but not
its right, orthogonal.

Apply \cref{thm:completion}. After finitely many attachments the
resulting category has a tilting generator \(P\oplus Q\), and its
inverse Serre functor maps \(\thick(P)\) strictly inside itself.
Put \(\Gamma=\End(P\oplus Q)\). The algebra \(\Gamma\) is finite
dimensional and has finite global dimension.
The sequence from \cref{thm:growth}, formed after fixing
\(\Gamma\), has the asserted global dimensions.
\end{proof}

\bigskip
\noindent\textit{Department of Mathematical Sciences, Tsinghua University, Beijing, China}\\
\textit{Email address:} {\hypersetup{urlcolor=blue}%
\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}}
\end{document}